\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxtext,newpxmath,booktabs,array,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathrm N}
\newcommand{\g}{\mathbf g}
\newcommand{\V}{\mathcal V}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\poly}{poly}

\newcommand{\UnifiedDecoding}{}
\newcommand{\GadgetReferences}{\bibitem{gmp} N. Genise, D. Micciancio and Y. Polyakov. \emph{Building an efficient lattice gadget toolkit: subgaussian sampling and more}. EUROCRYPT 2019. \href{https://eprint.iacr.org/2018/946}{Paper}.
\bibitem{kit} Y. Kitaoka. \emph{Arithmetic of quadratic forms}. Cambridge University Press, 1993, Theorem 7.1.1. See also G. Ivanyos, Á. Lelkes and L. Rónyai, \href{https://arxiv.org/abs/1211.1356}{Theorem 1}.
\bibitem{mic} D. Micciancio. \emph{The closest vector problem on gadget lattices: efficient algorithms and Voronoi geometry}. November 2026. \href{https://eprint.iacr.org/2026/2833}{ePrint 2026/2833}.
\bibitem{mp} D. Micciancio and C. Peikert. \emph{Trapdoors for lattices: simpler, tighter, faster, smaller}. EUROCRYPT 2012. \href{https://eprint.iacr.org/2011/501}{Paper}.

\bibitem{karp} R. M. Karp.
\emph{Reducibility among combinatorial problems}. In Complexity of Computer Computations (1972), 85--103.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Chapter}.
\bibitem{cvpp} D. Micciancio.
\emph{The hardness of the closest vector problem with preprocessing}.
IEEE Transactions on Information Theory 47 (2001), 1212--1215.
\href{https://cseweb.ucsd.edu/~daniele/papers/CVPP.pdf}{Paper}.
\bibitem{matsui} T. Matsui. \emph{NP-completeness of arithmetical restorations}.
Journal of Information Processing 21 (2013), 402--404.
\href{https://doi.org/10.2197/ipsjjip.21.402}{Paper}.
\bibitem{valiant} L. G. Valiant. \emph{The complexity of computing the permanent}.
Theoretical Computer Science 8 (1979), 189--201. \href{https://doi.org/10.1016/0304-3975(79)90044-6}{Paper}.

\bibitem{triangular} K. Bringmann, S. Cabello and M. T. M. Emmerich.
\emph{Maximum volume subset selection for anchored boxes}.
SoCG 2017, 22:1--22:15. \href{https://doi.org/10.4230/LIPIcs.SoCG.2017.22}{Article}.

\bibitem{bicheng} J. Bi and Q. Cheng. \emph{Lower bounds of shortest vector lengths in random NTRU lattices}. Theoretical Computer Science 560 (2014), 121--130. \href{https://eprint.iacr.org/2011/153}{Preprint}.
\bibitem{gz} P. Gaborit and G. Zémor. \emph{On the construction of dense lattices with a given automorphisms group}. Annales de l'Institut Fourier 57 (2007), 1051--1062. \href{https://www.numdam.org/item/AIF_2007__57_4_1051_0/}{Article}.
\bibitem{moustrou} P. Moustrou. \emph{On the density of cyclotomic lattices constructed from codes}. International Journal of Number Theory 13 (2017). \href{https://doi.org/10.1142/S1793042117500695}{Article}.
\bibitem{rsd} O. Regev and N. Stephens-Davidowitz. \emph{A reverse Minkowski theorem}. Annals of Mathematics 199 (2024), 1--49. \href{https://annals.math.princeton.edu/2024/199-1/p01}{Article}.
\bibitem{lprkit} V. Lyubashevsky, C. Peikert and O. Regev. \emph{A toolkit for Ring-LWE cryptography}. EUROCRYPT 2013. \href{https://web.eecs.umich.edu/~cpeikert/pubs/toolkit.pdf}{Paper}.
\bibitem{pmsntru} A. Pellet-Mary and D. Stehlé. \emph{On the hardness of the NTRU problem}. ASIACRYPT 2021. \href{https://eprint.iacr.org/2021/821}{Full version}.
\bibitem{ces} J. Conrad, J. Eisert and J.-P. Seifert. \emph{Good Gottesman--Kitaev--Preskill codes from the NTRU cryptosystem}. \href{https://arxiv.org/abs/2303.02432}{Paper}, 2024 version.

\bibitem{bakerwustholz} A. Baker and G. W\"ustholz. \emph{Logarithmic forms and group varieties}. Journal f\"ur die reine und angewandte Mathematik 442 (1993), 19--62. \href{https://doi.org/10.1515/crll.1993.442.19}{Article}.

\bibitem{ordroth} E. Ordentlich and R. M. Roth. \emph{Two-dimensional maximum-likelihood sequence detection is NP hard}. IEEE Transactions on Information Theory 57 (2011), 7661--7670. \href{https://ronny.cswp.cs.technion.ac.il/wp-content/uploads/sites/54/2016/05/isi.pdf}{Paper}.

\bibitem{lll} A. K. Lenstra, H. W. Lenstra, Jr., and L. Lovász. \emph{Factoring polynomials with rational coefficients}. Math. Ann. 261 (1982), 515--534. \href{https://doi.org/10.1007/BF01457454}{Article}.}
\newcommand{\paperauthor}{Alexander Kolpakov}
\newcommand{\paperbyline}{Alexander Kolpakov — Advent 2026}
\hypersetup{pdftitle={Small Carries, Large Moduli},pdfauthor={\paperauthor}}
\usepackage{iftex}
\ifPDFTeX
  \usepackage{newpxtext,newpxmath}
\else
\fi
\usepackage{xcolor}
\definecolor{PublicationLink}{HTML}{154B64}
\hypersetup{colorlinks=true,allcolors=PublicationLink}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\raggedright}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .6ex minus .3ex}{.9ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.6ex plus .2ex}
\makeatletter
\@ifclassloaded{book}{%
  \usepackage{fancyhdr}%
  \pagestyle{fancy}\fancyhf{}%
  \fancyhead[LE,RO]{\small\thepage}%
  \fancyhead[RE]{\small\itshape\nouppercase{\leftmark}}%
  \fancyhead[LO]{\small\itshape\nouppercase{\rightmark}}%
  \setlength{\headheight}{14pt}%
  \titleformat{\chapter}[hang]{\normalfont\huge\bfseries\raggedright}{\thechapter}{.65em}{}%
  \titlespacing*{\chapter}{0pt}{1.25\baselineskip}{1.15\baselineskip}%
}{}
\makeatother
\AtBeginDocument{%
  \setlength{\parindent}{1.15em}%
  \setlength{\parskip}{0pt plus .4pt}%
  \setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\begin{document}
\begin{center}
{\LARGE\bfseries Small Carries, Large Moduli\par}
\vspace{5pt}
{\large Exact decoding of power gadgets and dyadic cyclotomic lattices\par}
\vspace{5pt}{\normalsize \paperbyline\par}
\end{center}
\begin{abstract}
An integer can have many representations modulo \(q\). Given a noisy
observation of its digits, how do we find a nearest representation
and count the ties? For binary weights \(1,2,\ldots,2^{n-1}\), with
\(n=\lceil\log_2 q\rceil\), we give an exact algorithm using
\(O(n^{3/2})\) arithmetic operations for every \(q\ge2\). Its running
time comes from a geometric fact. Once the represented integer is
fixed, each carry in a nearest word has at most six possible values.
The argument extends to any fixed base.

For an ideal in a dyadic cyclotomic ring the same question takes a
different form. We compute, from a basis, which partial congruences
the remaining coordinates can satisfy. This gives exact shortest and
closest vectors in \(\exp(O(\log^2 n))\) time, up to polynomial bit
cost, for products of \(O(\log n)\) signed prime ideal factors over
polynomial-size primes. The two search problems can behave quite
differently on the same ideal. We give a family with three-term
generators for which the closest-vector decision problem is NP-complete,
yet the signed rotations of the generator are precisely its shortest
vectors. The final sections compare the predicted search sizes with
exact computations and examine which vectors minimize for a uniformly
random ring multiplier.
\end{abstract}

\section{What must one block tell the next?}
Imagine choosing the integer coordinates of a point nearest to a target
one at a time. A choice contributes a squared error immediately, but a
congruence may be settled only at the last coordinate. Two partial
answers can share one entry in a table if the same choices can follow
either of them with the same additional cost. Only their smaller cost
then matters. This observation underlies classical trellis decoding
\cite{forney}. The work in the two problems below is to find the data
that blocks must exchange and to prove a bound on their number.

Here is the form of the calculation we will use. Divide an ordered word
into adjacent intervals, starting from single blocks. A state at a cut
records what must pass between the two sides. An interval may also have
a label, for example a parity bit. Write \(D_I(a,b,h)\) for the least
cost on interval \(I\) with left and right states \(a,b\) and label \(h\).
An impossible entry has cost \(+\infty\). For adjacent intervals
\(I,J\), suppose a pair of partial solutions can be joined exactly when
their common state agrees and their labels obey a specified rule
\(\mathcal A(h_I,h_J,h)\). The cost of a join is the sum of the costs.
Then
\[
 D_{I\cup J}(a,b,h)=
   \min_{\substack{c,h_I,h_J\\\mathcal A(h_I,h_J,h)}}
       \bigl(D_I(a,c,h_I)+D_J(c,b,h_J)\bigr).
\]
Every feasible solution gives a pair on the right. Conversely an
attaining pair joins to a solution on the left. Induction from the
leaves proves the formula and stored choices recover a vector.
A chain with one fixed starting state and at most \(W\) states at each
cut costs \(O(NW^2)\) transitions for \(N\) blocks. A binary tree of
intervals costs \(O(NW^3)\) when the label alphabet has bounded size.
These counts are in addition to constructing the states and solving
the single blocks. If every representation is unique, adding the
products of child counts over tied choices also counts the minimizers.

For the power gadget we first choose the exact integer value represented
by all the digits. Within each such layer the state is an ordinary carry.
For an ideal we read blocks in an order determined by the dyadic field
tower. The state is a partial residue which the remaining blocks can
cancel. A parity label handles the prime above two. In the first
application the state bound comes from comparing a nearest point with
its neighbors. In the second it comes from indices of explicitly
computable sublattices. All stated bit bounds use rational inputs.

The same congruences lead to a distributional question. Two coupled
strings always admit the vectors coming from each string on its own.
How often does their interaction create a shorter word?
Section~\ref{sec:uniform-graph} counts such words by the ideal generated
by an input and its modulus. This leads to an exact answer for almost
every multiplier in a range where the modulus grows with the degree.

\paragraph{The lattice calculations used below.}
A lattice with rational basis matrix \(B\) consists of the vectors
\(Bz\) with \(z\) integral. The closest vector problem (CVP) minimizes
squared distance to a given point. The shortest vector problem (SVP)
minimizes squared distance to zero over nonzero lattice points. We use
two standard operations on integer matrices. Hermite normal form gives
a basis for the integer span of a list of columns. Smith normal form
diagonalizes an integer map by invertible integer changes of basis. It
therefore solves simultaneous integer equations, gives generators of
their kernel, and lists a finite quotient as a product of cyclic groups.
For example, to intersect two lattices with bases \(B,C\), clear
denominators and solve \(Bu=Cv\) in integers, then take the span of the
vectors \(Bu\) so obtained. These operations have polynomial bit cost.

Several blocks below are small Euclidean lattices in their own right.
The precise running times use the deterministic \(2^{O(h)}\) exact
lattice algorithm of Micciancio and Voulgaris in block dimension \(h\)
\cite{mv}, times a polynomial in the bit length. There is also a short
route to a quasipolynomial guarantee using ordinary basis reduction.
In a basis reduced by the Lenstra--Lenstra--Lovász algorithm \cite{lll} with parameter \(3/4\), the perpendicular
Gram--Schmidt vectors satisfy
\(\|b_i^*\|^2\le 2^{j-i}\|b_j^*\|^2\) for \(i\le j\).
In a prefix of length \(j\), project the target onto its span.
Rounding its coefficients successively from the last perpendicular
direction gives a point at squared distance at most
\(\tfrac14\sum_{i\le j}\|b_i^*\|^2\). The last integer coefficient
of any optimum must then be within \(2^{j/2}\) of its projected real
coefficient. Try those integers and solve the remaining prefix for
each shifted target, using a fresh rounding bound. For SVP at zero,
use \(\|b_1\|\) as the incumbent and require a nonzero prefix when
the suffix is zero. The same coefficient count applies. The product
over the levels is \(2^{O(h^2)}\), with polynomial-sized rational
arithmetic. This elementary substitute preserves quasipolynomial time
for polylogarithmic block dimensions. The sharper exponents stated
below use the cited bound.

\subsection*{Two decoding problems by hand}
Take three integer digits with weights \(1,2,4\). A receiver knows that
\(x_0+2x_1+4x_2\equiv1\pmod 5\) and observes
\(t=(1/2,1/2,1/2)\). Which transmitted digits minimize squared distance
to \(t\)? Every integer is at least \(1/2\) from \(1/2\), so the answer
costs at least \(3/4\). Equality requires three binary digits. The eight
binary words represent the integers \(0,\ldots,7\) once each, and just
\(1\) and \(6\) satisfy the congruence. The complete answer is therefore
\((1,0,0)\) and \((0,1,1)\), each at squared distance \(3/4\).

Here is how the algorithm counts both answers even though the
input permits arbitrary signed digits. Write \(M=x_0+2x_1+4x_2\) for
the exact integer represented. With \(g=(1,2,4)\) we have
\(\langle g,t\rangle=7/2\) and \(\|g\|^2=21\). Cauchy--Schwarz gives
\[
     (M-7/2)^2\leq21\|x-t\|^2 .
\]
The feasible word \((1,0,0)\) gives the cost bound \(3/4\). Testing
integers \(M\equiv1\pmod 5\) in this inequality leaves just \(M=1,6\).
Inside either layer the pair of integer carries is unique in the expression
\[
      x=(M+2z_0,\;2z_1-z_0,\;-z_1).
\]
Indeed the last digit fixes \(z_1\), the middle digit fixes \(z_0\),
and the first digit then follows from the equality defining \(M\).
The winning carry pairs are \((0,0)\) at \(M=1\) and \((-3,-1)\)
at \(M=6\). A tie count of two here means two distinct nearest points,
one in each layer. The scalar theorem below bounds the number of carries
an algorithm has to try even when the target is far from the origin.

An ideal gives a different reason that a small search can suffice.
Take the ring \(R=\mathbb Z[X]/(X^4+1)\), give its four coefficients
ordinary Euclidean length, and take \(I=(2+X^2)R\). Multiplying the even
part \(a+bX^2\) of a word by \(2+X^2\) sends its two coefficients to
\((2a-b,a+2b)\), since \(X^4=-1\). The odd part \(X(c+dX^2)\) obeys
the same rule independently. Thus every point of \(I\) has the form
\[
      (2a-b,\ 2c-d,\ a+2b,\ c+2d), \qquad
      \|x\|^2=5(a^2+b^2+c^2+d^2).
\]
The minimum nonzero squared length is \(5\); exactly one of \(a,b,c,d\)
must be \(1\) or \(-1\) to attain it. This proves both the minimum and
the count of eight signed shortest vectors. Each two-coordinate map has
determinant \(5\), so the ideal has index \(25\) in \(R\). Yet across the
cut separating the even and odd blocks there is only one state, because
every admissible even block can be joined to every admissible odd block.
The general ideal algorithm computes the number of states from an input
basis, including when different blocks impose conditions on one another.

\section{The congruence as a family of hyperplanes}
For an integer \(b\ge2\) set \(\g=(1,b,\ldots,b^{n-1})\). A power gadget represents residues modulo \(q\) by integer vectors. A residue usually has many representations. At \(t=0\) one may want the shortest representation. More generally, \(t\) specifies the point to which the representation should be as close as possible. Write
\[
   L_s=\{x\in\Z^n:\ip{\g}{x}\equiv s\pmod q\}.
\]
The zero residue gives the parity-check power-gadget lattice. The other residues give its translates. We use ordinary squared Euclidean distance. The arithmetic counts include exact comparisons and integer rounding. Targets are rational for bit-complexity statements.

Power gadgets and their direct sums are standard in lattice cryptography \cite{mp,gmp}. Micciancio gives an \(O(n)\) exact nearest-point algorithm for the parity-check gadget when \(q=b^n\), and asks whether polynomial or linear time extends to arbitrary moduli \cite[Theorem 4.3 and Section 8]{mic}. Earlier arbitrary-modulus gadget methods include bounded-distance decoding and sampling \cite{gmp}. The result below answers the polynomial-time question for the parity-check lattice at every fixed base and its standard digit length. We also give the dependence on a variable base and on a freely chosen dimension. Computing a closest point in its dual, also called the generator gadget up to scaling, is a separate problem.

\begin{theorem}\label{thm:scalar}
Let \(q,b\ge2\) and \(n\ge1\). Put \(S=\|\g\|^2=(b^{2n}-1)/(b^2-1)\). An exact closest vector to \(t\) in \(L_s\), its squared distance and the number of ties can be found deterministically in
\[
 O\!\left(n\left[1+\frac{(b+1)\sqrt{nS}}{q}\right]\right)
\]
arithmetic operations. For \(q\ge b^{n-1}\) this is \(O(bn^{3/2})\). All intermediate numbers have polynomial bit length for rational input. An exact shortest nonzero vector of \(L_0\) and the number of shortest vectors take \(O(n[1+\sqrt{(b^2+1)S}/q])\) operations, hence \(O(bn)\) when \(q\ge b^{n-1}\).
\end{theorem}

The dependence on the numerical base matters if it is an input. At standard length the bound is polynomial for polynomial-size \(b\) and quasipolynomial for quasipolynomial-size \(b\). At \(q=b^n\) the earlier linear-time algorithm gives the better bound. For a much longer gadget at a fixed modulus, the layer count can grow. The algorithm permits even and composite moduli.

\paragraph{Solving one equality.}
Fix \(M\equiv s\bmod q\) and suppose \(n\ge2\). Let \(E\) have columns \(b e_j-e_{j+1}\) for \(0\le j<n-1\), where \(e_j\) denotes a coordinate vector. Then
\[
       \{x\in\Z^n:\ip{\g}{x}=M\}=M e_0+E\Z^{n-1}.
\]
The columns have zero evaluation and are independent. Starting at the last coordinate of a zero-evaluation word, subtract integer multiples of the columns to eliminate all but the first coordinate, which must then be zero. The continuous projection of \(t\) onto this hyperplane is
\[
              y=t+\frac{M-\ip{\g}{t}}{S}\,\g .
\]
Solve \(Ec=y-Me_0\) from the last coordinate backwards. This gives a center for the search in each integer coordinate.

\begin{lemma}\label{lem:box}
For every closest point \(M e_0+Ez\) in the layer,
\[
           |z_j-c_j|\le \frac{b^2+1}{2(b-1)^2}\le\frac52
                     \qquad(0\le j<n-1).
\]
\end{lemma}
\begin{proof}
The term of the squared distance that varies with \(z\) is \((z-c)^{\mathsf T}G(z-c)\), where \(G=E^{\mathsf T}E\) has diagonal \(b^2+1\) and two neighboring diagonals \(-b\). Comparing \(z\) with \(z+e_j\) and \(z-e_j\) gives \(|(G(z-c))_j|\le(b^2+1)/2\). At a coordinate maximizing \(|z_j-c_j|\), the diagonal exceeds the sum of the absolute off-diagonal entries by at least \((b-1)^2\). This gives the bound.
\end{proof}

List the at most six integers in each interval. The first coordinate of a candidate word is \(M+bz_0\), its interior coordinates are \(bz_i-z_{i-1}\), and its last is \(-z_{n-2}\). For each value of \(z_i\), keep the least cost of a path ending there by trying the preceding values and adding the squared error in the new coordinate. Finally add the last coordinate's cost. A predecessor at every step returns a witness. Adding multiplicities when costs tie counts every nearest point, since each complete path is a distinct word and the lemma retained every optimum. An interior step has at most 36 transitions.

\paragraph{How many equalities?}
Choose \(M_0\equiv s\bmod q\) nearest to \(\ip{\g}{t}\), solve this first equality, and let \(B\) be its optimal squared cost. Discard any layer with \((M-\ip{\g}{t})^2>SB\) by orthogonal projection. Rounding the \(n-1\) entries of \(c\) in the first layer gives a bound on \(B\). The matrix \(E\) is the difference of two coordinate embeddings with coefficients \(b\) and \(1\), hence \(\|E\|_2\le b+1\). The normal and in-plane errors are orthogonal, so
\begin{equation}\label{eq:cover}
        B\le\frac{q^2}{4S}+\frac{(b+1)^2(n-1)}4 .
\end{equation}
Consequently there are at most \(1+\sqrt{1+(b+1)^2(n-1)S/q^2}\) candidate layers, including boundary ties. Price them and choose the best. For \(q\ge b^{n-1}\), \(\sqrt S/q\le b/\sqrt{b^2-1}\). For \(n=1\) ordinary rounding to \(s+q\Z\) suffices.

For shortest vectors the zero layer needs its best nonzero word. With zeros appended to the two ends of \(z\),
\[
      \|Ez\|^2=(b-1)^2\|z\|^2+b\sum_{i=0}^{n-1}(z_i-z_{i-1})^2,
             \qquad z_{-1}=z_{n-1}=0 .
\]
The differences of a nonzero word sum to zero and include at least two nonzero integers. Thus the zero-layer minimum is \(b^2+1\), with exactly the \(2(n-1)\) signed columns as minimizers. Use this value for \(B\) and price the other layers at \(t=0\). When \(n=1\) the shortest points are \(\pm q\). This proves the two operation bounds. With rational targets one common denominator suffices. Projection and backward substitution involve powers of \(b\) with \(O(n\log b)\) bits. Starting at \(M_0\), the search can stop in either direction using a comparison of integer squares. Costs and path counts have polynomial bit length.

\section{When the coefficients belong to another lattice}

One can replace each integer digit by a point of a Euclidean lattice \(D\). The target is now a sequence of vectors, and the objective is the sum of their squared errors. This gives the tensor-product problem discussed for nonorthogonal factors in \cite[Section 8]{mic}. A basis for \(D\) is supplied. If necessary, first project the targets onto its real span. The discarded squared distance is a known constant.

\begin{theorem}\label{thm:tensor}
Let \(D\) be any rank-\(m\) Euclidean lattice with a rational coordinate basis. For \(s\in D\), an exact closest point in
\[
       \{(x_0,\ldots,x_{n-1})\in D^n:\ \sum_i b^i x_i\in s+qD\}
\]
and an exact shortest nonzero vector at \(s=0\) take
\[
       2^{O(m)}\left(1+(b+1)\sqrt{nS}/q\right)^{O(m)}\poly(\beta)
\]
deterministic bit operations, where \(\beta\) is the full input length. At standard digit length the bound is \((nb)^{O(m)}\poly(\beta)\). Thus for fixed base the time is polynomial for fixed \(m\), and quasipolynomial for \(m\) polylogarithmic in \(\beta\). The zero-residue lattice is \(L_0\otimes D\), as is seen by expanding each \(x_i\) in a basis of \(D\).
\end{theorem}

\begin{proof}
Write \(\V(D)\) for the points in the span of \(D\) at least as close to zero as to any other member of \(D\). This Voronoi cell is convex, symmetric about zero, and characterized by \(2|\ip{y}{u}|\le\|u\|^2\) for all \(u\in D\). We use a simple way to cover the lattice points in a translate \(c+k\V(D)\). Pick an integer \(T>k\). In each of the \(T^m\) cosets of \(TD\) in \(D\), compute one closest point to \(c\). Every point in the translate occurs in this list because its displacement is strictly inside \(T\V(D)\) and it is the unique closest member of its coset. The list may contain further points, all of which belong to \(D\). Constructing it takes \(T^m2^{O(m)}\poly(\beta,\log T)\) bit operations by exact CVP in dimension \(m\) \cite{mv}.

Let \(x\) be an optimum and \(h_i=x_i-t_i\). For \(u\in D\setminus\{0\}\), the scalar vector with coordinates \(\ip{h_i}{u}/\|u\|^2\) belongs to \(\V(L_0)\). Indeed every \(v\in L_0\) gives two admissible moves \(x\pm v\otimes u\). Comparing costs gives the defining inequalities for \(\V(L_0)\). For a target in \(\V(L_0)\), zero is closest, so equation~\eqref{eq:cover} bounds the squared radius of the cell by \(R_0^2=q^2/(4S)+(b+1)^2(n-1)/4\). By Cauchy--Schwarz, for every \(u\in D\),
\[
  2\left|\left\langle\frac{\sum_i b^i h_i}{q},u\right\rangle\right|
    \le K\|u\|^2,\qquad
      K=\sqrt{1+(b+1)^2(n-1)S/q^2}.
\]
Here \(K=2\sqrt S\,R_0/q\). The layer label \((\sum_i b^i x_i-s)/q\) therefore lies in \(c_0+K\V(D)\), with \(c_0=(\sum_i b^i t_i-s)/q\). Taking \(T=\lfloor K\rfloor+1\) gives a list covering every optimal layer, regardless of the shape of \(D\).

In a fixed layer \(\sum_i b^i x_i=M\), write \(x=M e_0+Ez\) with \(z\in D^{n-1}\), where \(M e_0\) means \((M,0,\ldots,0)\). Projection yields real vector centers \(c_j\) exactly as in the scalar problem. Put \(w=z-c\). Comparing a layer optimum with the moves \(z_j\mapsto z_j\pm u\) for all \(u\in D\) gives \((Gw)_j\in(b^2+1)\V(D)\). The largest absolute row sum of \(G^{-1}\) is at most \((b-1)^{-2}\). Indeed, choosing a coordinate of largest magnitude in any scalar vector \(a\) gives \(\|Ga\|_\infty\ge(b-1)^2\|a\|_\infty\). By convexity and symmetry of the cell this gives \(w_j\in5\V(D)\). Use \(T=6\) to obtain at most \(6^m\) candidates at each position. Apply the same path minimization with vector-valued transitions and Euclidean squared costs. Every candidate word is feasible and every optimum appears. There are at most \(T^m\) outer classes, and each uses at most \(n6^m\) local closest-point calls and \(n6^{2m}\) transitions. This proves the CVP assertion. The case \(n=1\) is a single call on \(qD\).

For SVP first compute a shortest pure tensor, meaning \(v\otimes u\) with nonzero \(v\in L_0\) and \(u\in D\). This takes the scalar shortest-vector algorithm and one rank-\(m\) SVP call. Every nonzero tensor of matrix rank one is a pure tensor because in integral bases its columns are integer multiples of a single primitive integer column. For any shortest tensor of matrix rank at least two, none of the pure-tensor moves used above can send it to zero. All the same comparisons therefore hold. Run the layer and position searches at target zero, keeping a flag that requires at least one nonzero physical coordinate. Compare their best nonzero output, if any, with the pure-tensor incumbent. This covers both cases.
\end{proof}

There is a simpler shortest-vector result for small bases, valid for every dimension of \(D\). Write \(\mu\) for squared minimum. For \(2\le b\le6\), every shortest vector in \(L_0\otimes D\) is a pure tensor and \(\mu(L_0\otimes D)=\mu(L_0)\mu(D)\). This is a consequence of Kitaoka's theorem that a factor of rank at most 43 has only pure shortest tensors \cite{kit}. For \(n\ge2\), we have \(\mu(L_0)\le b^2+1\le37\). The product of two shortest vectors is an incumbent, so a shortest tensor has at most 37 nonzero physical rows, each costing at least \(\mu(D)\). Restrict \(L_0\) to the coordinates in their support by requiring zeros elsewhere. Expansion in a basis of \(D\) shows that the tensor belongs to the product with this restricted lattice. It is still shortest there, and the first factor now has rank at most 37. The case \(n=1\) is immediate. This identity reduces tensor SVP to the two separate minima. Finding a shortest vector of an arbitrary \(D\) retains its own complexity.

\section{Two strings coupled by one multiplier}\label{sec:two-strings}

Write \(X=x(b)=\sum_{i<n}x_i b^i\) and \(Y=y(b)\) for the evaluations
of two integer strings. A unit \(A\bmod q\) defines the full lattice
\[
   \Lambda_{b,q,A}=\{(x,y)\in\Z^{2n}: X\equiv AY\pmod q\}.
\]
Both strings have ordinary Euclidean cost. Given a target \(t\) and
a squared radius \(R\), decision-CVP asks whether
\(\|w-t\|^2\le R\) for some \(w\in\Lambda_{b,q,A}\).
With \(\phi(x,y)=X-AY\), an integer basis consists of \(qe_0\) and
\(e_j-(\phi(e_j)\bmod q)e_0\) for \(1\le j<2n\), since the
coefficient of the first coordinate is one.

\begin{theorem}\label{thm:two-strings}\label{thm:digit-pair-hardness}
Decision-CVP is NP-complete in each of the three families
\[
 (b,q)=(2,2^n),\qquad (2,2^n+1),\qquad (3,(3^n+1)/2),
\]
with \(n\) a power of two and \(A\) a unit. The targets use only
\(0,1/2,1\). The reduction fixes the lattice and radius for each
part size in the source matching problem. Only the target depends
on the allowed triples.
The first and third families have the standard length
\(n=\lceil\log_b q\rceil\). In the second family that length is \(n+1\).
\end{theorem}

We reduce three-dimensional matching \cite{karp}. Micciancio studied
the fixed-lattice question for general CVP \cite{cvpp}, and Matsui
proved hardness for restoring missing digits in schoolbook
multiplication at fixed bases of at least three \cite{matsui}.
Liu, Feng and Pan used products to check incidences
and a fixed list of triples to encode the instance in a target mask
\cite[Sections 3.1 and 4]{liu}. Here three groups of digits in a
single integer product check the three matching constraints.

\begin{proof}
Identify each of the three parts with \(D=\{0,\ldots,d-1\}\). The
input specifies a subset of the \(v=d^3\) triples \(j\in D^3\).
A perfect matching selects allowed triples so that each element of
each part appears exactly once. Set \(c=2d+1\), \(w=(1,c,c^2)\),
\(\alpha(j)=w\cdot j\), and \(F=(d-1)(1+c+c^2)\). Choose the least
\(L\ge1\) with \(Z=b^L>d^2\). For a Boolean choice \(\epsilon_j\)
of triples, form
\[
 Y=\sum_{j\in D^3}\epsilon_j Z^{\alpha(j)},\qquad
 C_\ell=\prod_{t\ne\ell}\sum_{h=0}^{d-1} Z^{w_t h},\qquad
 A_0=1+\sum_{\ell=1}^3 Z^{B_\ell} C_\ell,\quad B_\ell=\ell(2F+1).
\]
The low digits of \(A_0Y\) represent \(Y\). Band \(\ell\) occupies
base-\(Z\) positions in \([B_\ell,B_\ell+2F]\), disjoint from the
other bands and the low digits. Its offsets have the form
\(\sum_t w_t k_t\), with \(k_\ell=j_\ell\) and
\(k_t=j_t+h_t\le2d-2<c\) for \(t\ne\ell\). The offset therefore
determines all three \(k_t\). Each selected \(j\) with the given
\(j_\ell\) contributes at most once, because \(j\) then determines
the two \(h_t\). Every coefficient is at most \(d^2<Z\), so there
are no carries between these digits. In particular the digit at
\[
  B_\ell+w_\ell a+\sum_{t\ne\ell}w_t(d-1)
  \qquad (a\in D)
\]
counts precisely the selected triples with \(j_\ell=a\), since each such
triple contributes with \(h_t=d-1-j_t\). In a perfect matching every
coefficient throughout each band is zero or one, since its prescribed
\(j_\ell\) occurs in just one selected triple.

Take the least power of two
\(n\ge\max\{64,8v,32L(B_3+2F+2)\}\).
For \(q=2^n\), take the odd multiplier \(A=A_0\). For either remaining
modulus use \(A=A_0+b^e\) for the least \(n/2\le e<3n/4\) with
\(\gcd(A,q)=1\). Such an exponent can be found by scanning gcds.
Indeed \(q\) is odd, and each prime \(p\mid q\) gives \(b\) order
\(2n\) modulo \(p\), because \(b^n=-1\bmod p\) and \(n\) is dyadic.
Thus \(p\ge2n+1\) and excludes at most one candidate exponent.
There are fewer than \(n/4\) distinct prime divisors, since
\(q\le3^n\) and \(2n+1>3^4\). The extra term places isolated bits at
\(e+L\alpha(j)\), above the original digits and below \(7n/8\).
In all cases \(0\le AY<b^{7n/8}<q\) and its \(v\) highest digit
positions are zero, since \(v\le n/8\).
The dimension is \(O(d^3\log(2d))\), all integers have
\(O(n)\) bits, and all parameters so far depend only on \(d\) and the
chosen family.

A target entry \(1/2\) allows either zero or one at its minimum
squared cost \(1/4\). An entry zero or one pins that digit at cost zero.
In \(y\), allow a bit at \(L\alpha(j)\) for each allowed triple and pin all
other digits to zero. In \(x\), pin the \(L\) base-\(b\) digits of each
of the \(3d\) displayed count positions to \((1,0,\ldots,0)\), least
significant first. Assign the \(v\) highest positions bijectively to
the triples in lexicographic order. Pin each to zero if its triple is
allowed, and allow a bit otherwise. Allow a bit at all remaining positions of \(x\).
There are exactly \(n-3dL\) half entries across the two strings,
so set \(R=(n-3dL)/4\). A word within this squared radius must attain
each coordinate minimum. Every resulting Boolean \(x\) satisfies
\(0\le X<q\), since its maximum is \(2^n-1\) in binary and
\((3^n-1)/2=q-1\) in ternary. Thus the congruence forces the integer
equality \(X=AY\). Its pinned blocks demand precisely one selected
triple through each element. Conversely a perfect matching gives Boolean
digits at every position of \(AY\), satisfies all pins and attains \(R\).
A candidate within the input radius has polynomial coordinate bit
length and can be checked directly, giving NP membership.
\end{proof}

In the odd binary case these graphs even have a two-column basis
over the dyadic cyclotomic ring \(R=\Z[\zeta]\), with \(\zeta\) a
primitive \(2n\)-th root of unity. Setting \(\zeta=2\) gives
\(R/(2-\zeta)R\simeq\Z/(2^n+1)\Z\). The columns
\((A,1)\) and \((2-\zeta,0)\) therefore generate the graph freely.
Only one column couples neighboring coefficient positions.

A uniform deterministic classical quasipolynomial-time decoder for any one of the three
families would put every problem in NP in quasipolynomial time.
Polynomial-size lattice advice and polynomial-time online decoding
would put NP in \(\mathsf P/\mathrm{poly}\), since the length of the
allowed-triple mask determines \(d\).

Counting all tied closest points is also \(\#\mathsf P\)-hard under
polynomial-time Turing reductions. Given a bipartite graph on two
parts of size \(d\), allow triple \((i,j,i)\) for each edge \((i,j)\).
A bipartite matching algorithm first tests whether a perfect matching
exists. If it does, the squared minimum distance is \(R\), and every
perfect matching gives exactly one nearest point because the digits
of \(AY\) are unique. Counting these points would compute the
permanent of the bipartite adjacency matrix \cite{valiant}. If no
perfect matching exists, its permanent is already known to be zero.

For shortest vectors there is a simpler calculation. Suppose \(q\mid b^n\),
and take the first nonzero digit pair \((x_j,y_j)\) of a feasible word.
Multiply its congruence by \(b^{n-1-j}\). All later terms vanish, so
this pair alone is feasible in the last position. Euclidean costs add
across positions. It follows that every shortest word occupies one
position, and the squared minimum is that of the planar lattice
\[
   \{(u,v)\in\Z^2:u\equiv Av\pmod{q/\gcd(q,b^{n-1})}\}.
\]
Gauss reduction solves this planar problem in polynomial bit time,
even for a variable base. In particular \(b=2,\ q=2^n\) and odd \(A\)
give squared minimum two, attained by the pair \((1,1)\) in the last
position. There is also a polynomial algorithm at every fixed base, for any
\(q,A\) and \(n\ge2\). The word with \((b,-1)\) in the first two
positions of one stream and zeros elsewhere has evaluation zero and
squared norm \(b^2+1\). Enumerate all vectors through that squared norm
and test the congruence. Each uses at most \(b^2+1\) nonzero positions
and each entry has absolute value at most \(b\), giving
\(n^{O(b^2)}\) trials for fixed \(b\).

For an exact finite check, at \(d=2\) the eight triples give 256
selection masks. In each of the three modulus families, the four
perfect matchings were precisely the selections giving admissible
products. Of the 256 possible targets, 175 attained the threshold
and 81 did not. In a separate 16-coordinate check with \(q=256\),
\(A=15\) and the same squared threshold \(5/4\), direct distance
enumeration gave \(5/4\) when the sole triple was allowed and \(9/4\)
when it was forbidden.

\section{Two and three nonzero generator coefficients}
\label{sec:three-shifts}

Write \(R_n=\Z[X]/(X^n+1)\) for dyadic \(n\), with the Euclidean norm
of the coefficient vector. Multiplication by \(X\) is the signed cyclic
shift \(P\). Liu, Feng and Pan proved NP-completeness of exact CVP on
principal ideals of \(R_n\), including families fixed before the target
is given \cite{liu}. Ordentlich and Roth earlier proved hardness of
Euclidean detection for a fixed three-term filter on a two-dimensional
binary array \cite[Theorem~1.3]{ordroth}. Our variables range over the
full integer lattice in a single negacyclic ring. Here three nonzero
coefficients with fixed values suffice. The number of coefficients is sharp for a supplied generator.

\begin{proposition}\label{prop:two-shift-cvp}
Exact CVP for a principal ideal with a supplied one- or two-term rational
generator takes deterministic polynomial time.
\end{proposition}

\begin{proof}
A monomial gives a scaled orthogonal basis. Otherwise rotate the generator
to \(a-bX^j\), \(0<j<n\), and put \(B=aI-bP^j\).
Each signed cycle of \(P^j\) has even length \(m=n/\gcd(n,j)\) and sign
product \(-1\). Its eigenvalues are the roots of \(Z^m+1\), all at
angular distance at least \(\pi/m\) from both \(1\) and \(-1\).
Thus on each cycle the singular values of \(B\) lie between
\((|a|+|b|)\sin(\pi/(2m))\ge (|a|+|b|)/m\) and \(|a|+|b|\).
For target \(T\), rounding \(s=B^{-1}T\) on this cycle gives error of
length at most \((|a|+|b|)\sqrt m/2\). Every optimum on the cycle
therefore has \(|x_i-s_i|\le m\sqrt m/2\). Each coordinate has
polynomially many integer choices, and each squared residual involves
only adjacent choices. Fix the first choice, propagate minimum costs
along the cycle, and charge the closing edge. The cycles are independent.
Exact rational comparisons and predecessor pointers recover a closest
vector in polynomial bit time.
\end{proof}

\begin{theorem}\label{thm:three-shift-cvp}
Fix an integer \(M\ge9\) and \(\delta\in\{0,1\}\). For powers of two
\(L\ge4\), put
\[
 n=L^2,\quad h=L+\delta,\quad g_L=M+X+X^h,\quad
 I_L=g_LR_n,\quad Q=8n(M+2).
\]
Exact decision-CVP on this family is NP-complete even for targets in
\(Q^{-1}\Z^n\) whose coordinates are bounded by a constant depending only
on \(M\). Finding a closest vector is NP-hard. The only shortest vectors
of \(I_L\) are the \(2n\) signed rotations of \(g_L\), of squared length
\(M^2+2\), and its multiplication basis attains every successive minimum.
If \(M\) is odd and \(h=L+1\), every rational prime dividing
\([R_n:I_L]\) splits completely in \(\Q(\zeta_{2n})\).
\end{theorem}

\begin{proof}
Bringmann, Cabello and Emmerich prove NP-completeness of independent set
on induced subgraphs of the triangular grid, using a polynomial-size
grid drawing \cite[Lemma~3.1]{triangular}. In integer coordinates the
six neighbor differences are
\(\pm(1,0),\pm(0,1),\pm(-1,1)\). On each axis shorten gaps between
successive occupied coordinates to at most two, preserving all unit
and zero differences. Translate the sites into \([0,b]^2\) with
\(b\le2|S_0|\) for the input set \(S_0\), choose the least dyadic
\(L\ge4(b+1)\), and encode
\((i,j)\) by \(i+hj\). Let \(S\) be the resulting site set,
\(s=\mathbf 1_S\), and \(\alpha(S)\) its independence number.
The encoded sites lie in the first half of the coefficient vector.
Two differ by one of the lags \(1,h,h-1\) in absolute value exactly
when they are grid neighbors, since their first-coordinate difference
has magnitude at most \(b\). The spacing also excludes wraparound
interactions on \(S\).

Put \(B=MI+P+P^h\) and \(H=B^{\mathsf T}B\).
The diagonal of \(H\) is \(D=M^2+2\), and the absolute off-diagonal
row sum is \(r=4M+2\). On \(S\), its three nonzero off-diagonal lags
have positive entries \(M,M,1\), respectively. Define the rational
target \(T\) by \(2B^{\mathsf T}T=(D+1)s\). The inverse exists since
\(\|P+P^h\|_2\le2<M\). We first establish the exact identity
\[
       \operatorname{dist}(T,I_L)^2=\|T\|^2-\alpha(S).
\]
The same localization argument will handle rounding. Write
\(2B^{\mathsf T}T'=(D+1)s+d\), with \(\|d\|_\infty\le1/8\).
If \(Bx\) is closest to \(T'\), testing \(x\pm e_i\) gives
\[
       |2(Hx)_i-(D+1)s_i-d_i|\le D .
\]
At a coordinate of maximum \(|x_i|\) this implies
\(\|x\|_\infty\le(2D+1+1/8)/(2(D-r))<2\) for \(M\ge9\).
Thus all entries are \(0,\pm1\). Off \(S\), a nonzero entry would give
\(|(Hx)_i|\ge D-r>(D+1/8)/2\). On \(S\), a negative entry would give
\((Hx)_i\le-D+r<0\), whereas the coordinate test gives
\((Hx)_i\ge(1-1/8)/2\).
Hence \(x=\mathbf 1_U\) for some \(U\subseteq S\).
Expanding the objective gives
\[
 \|Bx-T'\|^2-\|T'\|^2
   =-|U|+2\sum_{\{i,j\}\subseteq U,\ H_{ij}>0}H_{ij}
          -\sum_{i\in U}d_i .
\]
If \(U\) contains an edge, deleting either endpoint strictly decreases
this expression, since an occupied edge costs at least two. For \(T'=T\)
we have \(d=0\), proving the identity and identifying the closest
vectors exactly with the maximum independent sets.

Now round each coordinate of \(T\) to the nearest multiple of \(1/Q\)
to obtain \(T'\). Then \(\|d\|_\infty\le(M+2)/Q=1/(8n)\), so the
perturbation of every binary cost is at most \(1/8\). All closest
vectors still give maximum independent sets. In particular
\(\alpha(S)\ge k\) if and only if
\(\operatorname{dist}(T',I_L)^2\le\|T'\|^2-k+1/2\).
The inverse bound \(\|(B^{\mathsf T})^{-1}\|_\infty\le1/(M-2)\)
gives \(\|T\|_\infty\le(D+1)/(2(M-2))\). Thus the rounded numerators
are \(O_M(n)\), and rational linear solving and rounding take
polynomial bit time. A negative squared decision bound is an immediate
NO instance and may be replaced by any fixed NO instance. Membership
in NP follows by certifying an integer preimage \(x\), whose bit length
is polynomial since \(\|Bx\|\ge(M-2)\|x\|\).

Finally, every signed coordinate word has image of squared length \(D\).
Every other nonzero integer word has image of squared length at least
\(2(M-2)^2>D\). The \(n\) rotations giving the multiplication basis
are independent, proving the assertion about successive minima.

For the splitting assertion, write \(\zeta=\zeta_{2n}\) and suppose
that \(M\) and \(h=L+1\) are odd. At the unique prime over two,
\(\zeta\) reduces to one and \(g_L\) reduces to one. Let \(P_0\mid I_L\)
lie over an odd \(p\), and write \(\alpha=\zeta\bmod P_0\) and
\(\beta=\alpha^h\). Then \(\alpha\) has order \(2n\), since
\(\alpha^n=-1\) and \(2n\) is a power of two. Also \(p\nmid M\):
otherwise \(\alpha+\beta=0\) would give
\(\alpha^{h-1}=-1\), although \(0<h-1<n\).
For the involution \(\sigma(\zeta)=-\zeta\) we have
\(\sigma(g_L)=2M-g_L\). Thus \(I_L\) and \(\sigma(I_L)\) are coprime.

The decomposition group at \(P_0\) is generated by
\(\zeta\mapsto\zeta^p\). If \(p\bmod 2n\) had order greater than two,
the involution in its cyclic subgroup would be an even power of \(p\),
and hence \(1\bmod4\). The only nonidentity involution \(1\bmod4\) is
\(1+n\bmod 2n\), as follows from factoring \(u^2-1\). This would place
\(\sigma\) in the decomposition group, contrary to coprimality.
The involution \(1+n\) itself is excluded for the same reason. The two
remaining possibilities other than \(1\) are \(-1\) and \(n-1\).
In these cases, respectively, put \(s_0=1\) and \(s_0=-1\).
Then \(\alpha^p=s_0/\alpha\) and \(\beta^p=s_0/\beta\), since \(h\)
is odd. Applying Frobenius to \(\alpha+\beta=-M\) gives
\(s_0(\alpha+\beta)/(\alpha\beta)=-M\). As \(p\nmid M\), this forces
\(\alpha^{h+1}=\alpha\beta=s_0\), impossible for \(0<h+1=L+2<n\).
Consequently \(p\equiv1\bmod 2n\), which proves complete splitting.
\end{proof}

For arbitrary rational targets on this trinomial family, exact CVP also
has a \(2^{O(\sqrt n)}\) algorithm up to polynomial bit cost. At an
optimum the coordinate test gives
\(\|x-B^{-1}T\|_\infty\le D/(2(D-r))<1\), so each coordinate has at
most two possible integers. Every interaction spans at most \(h\)
positions in cyclic order. Fix the first \(h\) labels, retain the last
\(h\) in each subsequent dynamic-programming state, and charge closing
interactions with their original signs.

For \(h=L=4\) in degree 16, an exact enumeration checked all 512 masks in a
three-by-three patch for \(g=9+X+X^4\). It recovered all 1,132 closest
vectors across the exact targets. Rounding the target coordinates to
denominator 705 kept the predicted independence number for every mask
and broke nearest-point ties on 305 of them. The shortest shell had
32 vectors of squared length 83. For the completely split choice
\(h=5\) at the same degree, 15 further masks gave all 24 predicted
closest points. The ideal norm is \(193\cdot276449\cdot34815041\);
each factor is prime and congruent to one modulo 32. 

For odd \(M\) and \(h=L+1\), one can also compute the minimum cost
of removing the part extended from a proper standard subfield
\(E=\Q(\zeta^{\,e})\), where \(e\mid n\) and \(e\ge2\).
The involution \(\sigma\) fixes \(E\). Over each prime of \(E\),
every \(P_0\) of positive valuation in \(I_L\) is paired with a
distinct \(\sigma(P_0)\) of valuation zero. At least half of the
valuations upstairs are therefore zero. Zero is a median, so subtracting
a common integer valuation cannot decrease the sum of their absolute
values. Writing \(p(P_0)\) for the rational prime below \(P_0\), the
least residual product of rational primes, counted with absolute
valuation multiplicity over all odd prime ideals, is consequently
\[
    \prod_{P_0\mid I_L} p(P_0)^{v_{P_0}(I_L)}
      =[R_n:I_L]=|\det B|\ \ge (M-2)^n .
\]
The equality uses complete splitting; the bound follows from the
least singular value of \(B\).

\section{Exact shortest vectors for trinomials of bounded coefficient height}
\label{sec:trinomial-svp}

Let \(R=\Z[\zeta]\), where \(\zeta=\zeta_{2n}\) and \(n\) is a power
of two. Write \(\|x\|\) for the Euclidean norm in the power basis.
For three rational coefficients their \emph{primitive height} \(H\)
is the largest absolute coefficient after clearing denominators and
dividing by the common integer content. These operations scale all
lengths equally. When the height is fixed independently of the degree,
one can already enumerate integral ideal words through the squared
length of the generator. The question here is how to handle growing
height while allowing the three positions to be arbitrarily far apart.

\begin{theorem}\label{thm:trinomial-svp}
Given a generator \(g\) of three nonzero terms in distinct coefficient
positions, an exact shortest vector of \(gR\) can be found
deterministically in
\[
       \exp\!\bigl(O(\log^2(2H)\log^2(2n))\bigr)\operatorname{poly}(\beta)
\]
bit operations, where \(\beta\) is the input bit length. In particular
the time is quasipolynomial for \(\log(2H)=(\log n)^{O(1)}\), without
restrictions on the three positions. More precisely, if \(A\) is the
largest coefficient magnitude after primitive normalization, put
\[
 k=\min\{j\ge0: \min_\sigma|\sigma(g)|\ge A\,2^{-j}\},
\]
using the normalized \(g\). The time is
\(\exp(O((1+k)\log(2n)+(1+k)^2))\operatorname{poly}(\beta)\). If the largest magnitude
is at least the sum of the other two, the time is polynomial regardless
of \(H\).
\end{theorem}

\begin{proof}
Multiplying by a signed monomial and absorbing coefficient signs into
the remaining monomials gives \(g=A+B U+C V\), with \(A\ge B\ge C>0\).
The signed monomials \(U,V\) act by isometries. The word \(g\) gives the
squared incumbent \(D=A^2+B^2+C^2\). We search for a nonzero multiplier
\(x\) with \(\|gx\|^2\le D\). For any \(F\in R\), the pointwise
bound \(|\sigma(F)|\le b|\sigma(g)|/A\) at all embeddings implies
\(\|Fx\|\le b\|gx\|/A\) by the Fourier expression for the coefficient
norm. If \(F\ne0\), a bound \(\|Fx\|^2\le J\) thus gives a finite
search. List nonzero integral \(y\) of squared norm at most \(J\),
form \(x=y/F\) in the field, retain the integral \(x\), and compare
\(\|gx\|^2\). There are at most \((2n+1)^{\lfloor J\rfloor}\)
candidates, since \(\|y\|_1\le\|y\|^2\).

When \(A\ge B+C\), take \(F=(1+U)^2\), which is nonzero since \(U\)
is nonconstant. Write \(u=\sigma(U), v=\sigma(V)\). As \(|1+u|\le2\),
\[
 \operatorname{Re}\sigma(g)
 =A-B-C+\tfrac B2|1+u|^2+\tfrac C2|1+v|^2
 \ \ge\ \tfrac{A+B-C}{4}|1+u|^2
 \ \ge\ \tfrac A4 |\sigma(F)|.
\]
Here \(D\le2A^2\), so \(J=32\) suffices, including the collinear
boundary \(A=B+C\).

Suppose henceforth \(A<B+C\). The rational number
\(s=(C^2-A^2-B^2)/(AB)\) lies in \((-2,-1]\).
The triangle and reverse triangle inequalities give
\[
 \left|u+u^{-1}-s\right|
 =\frac{\big|\,|A+Bu|^2-C^2\big|}{AB}
 \le \frac{A+B+C}{AB}\,|\sigma(g)|
 \le 6\,|\sigma(g)|/A ,
 \tag{*}
\]
since \(B>A/2\). To compute \(k\) exactly, use the integral multiplication
matrix \(G\) of \(g\). Test whether \(4^jG^{\mathsf T}G-A^2I\) is
positive semidefinite, for increasing \(j\) from zero. This rational
test is polynomial, for example by the coefficients of the characteristic
polynomial of the negative of this symmetric matrix. Its eigenvalues
are real, so its characteristic polynomial has all coefficients
nonnegative exactly when it has no positive root. Since
\(|\det G|\ge1\) and every singular value is at most \(3H\),
\(k=O(n\log(2H))\); computing it takes polynomial bit time.

We construct a finite list of integer polynomials. For each minimizing
\(x\), at least one polynomial in the list will send \(x\) to a word
of squared length \(O(1+k)\). The choice may depend on \(x\).
Put \(t=30(k+1)\) and \(\gamma=2^{-k}\). Starting at
\(q_{-2}=q_{-1}=0\), build a binary tree of depth \(t\). At step \(j\)
take the representative \(r\in[-1/2,1/2)\) of
\(s q_{j-1}-q_{j-2}\) modulo one. Set \(q_j=r+1\) or \(r-1\), with
respective probabilities \((1-r)/2\) and \((1+r)/2\). The algorithm
visits both branches. These probabilities give conditional mean zero,
a bound \(|q_j|\le3/2\), and probability at most \((3/4)^t\) for any
one path. Form its two polynomials
\[
 Q(Z)=\sum_{j=0}^{t-1}q_j Z^j,\qquad
 P(Z)=\sum_{j=0}^{t-1}(q_j-sq_{j-1}+q_{j-2})Z^j .
\]
The coefficients of \(P\) are integers. The product
\((1-sZ+Z^2)Q\) differs from \(P\) only in the last two terms, with
coefficients \(q_{t-2}-s q_{t-1}\) and \(q_{t-1}\).

Fix a minimizing \(x\). Conditional mean zero gives
\(\mathbb E(q_iq_j)=0\) for \(i<j\). Consequently
\(\mathbb E|Q(u)|^2\le9t/4\) at every point of the unit circle.
Averaging over embeddings and applying Markov's inequality shows that
paths of total probability at least one half satisfy
\(\|Q(U)gx\|^2\le (9t/2)\|gx\|^2\).
Partition the square of terminal states \((q_{t-2},q_{t-1})\) into at
most \(16\gamma^{-2}\) boxes of side at most \(\gamma\).
There are at least \((4/3)^t/2>16\gamma^{-2}\) good paths, so two
distinct good paths land in one box. Write \(\Delta\) for their
difference. Their first different step has coefficient difference two
in absolute value in \(\Delta P\). Thus if
\([\Q(U):\Q]\ge t\), the integral element \(F=\Delta P(U)\) is nonzero.
On the unit circle the last two terms of the difference have magnitude
at most \(4\gamma\) in total. Also
\(|1-su+u^2|=|u+u^{-1}-s|\). By \((*)\) and
\(\gamma\|x\|\le\|gx\|/A\),
\[
 \|Fx\|\le \frac6A\|\Delta Q(U)gx\|+4\gamma\|x\|
        \le \bigl(12\sqrt{9t/2}+4\bigr)\|gx\|/A .
\]
Since \(D\le3A^2\), the promised squared length follows. Try every
pair of distinct paths ending in one box, then enumerate integral
outputs through that bound and divide by \(F\). There are at most
\(4^t\) pairs. All the rational states have bit length
\(O(t\log(2H)+\log(2t))\), since their denominators divide successive
powers of the denominator of \(s\). This branch costs
\(n^{O(1+k)}\operatorname{poly}(\beta)\).

It remains to handle \([\Q(U):\Q]<t\), where polynomial
evaluation could give zero. Write \(U=\pm\zeta^a\), \(0<a<n\), and
put \(m=n/\gcd(n,a)\). Then \(U\) has order \(2m\), its field
has degree \(m\), and its underlying permutation partitions the
coefficient positions into cycles of size \(m<t\). In this branch
the polynomial construction can be skipped. Each coordinate of a multiplier
through the incumbent has magnitude at most
\(\sqrt D\,2^k/A\le\sqrt3\,2^k\). Enumerate the resulting integral
labels on each \(m\)-site block, at most \(2^{O((k+1)m)}\) per block.
Multiplication by \(V\) permutes the blocks. Within each cycle of
blocks, a residual block of \(gx\) depends only on its own label and
the preceding one, with the signs given by the original shifts.
Fix the first label, minimize the squared residual along the cycle by
dynamic programming, and include its closing contribution. A flag
records whether a nonzero label has occurred. A one-block cycle can
be priced directly. The cycles have additive costs, so the least of
their nonzero optima is the full minimum. Storing predecessors gives
a witness. This branch costs \(2^{O((1+k)^2)}\operatorname{poly}(n,\beta)\)
and applies also when \(t\) exceeds the ambient degree.

Finally we bound \(k\) by the primitive height in the strict triangle
case. Let \(\eta,\eta^{-1}\) be the roots of \(Z^2-sZ+1\), both on the
unit circle. They generate a quadratic field. Their absolute
logarithmic Weil height is at most \(\log H\), since their primitive
quadratic has leading coefficient at most \(AB\le H^2\).
Take \(N=2n\). If \(\eta\) is a root of unity, its trace \(s\) is a
rational integer, hence \(s=-1\). Its order is then three and
\(|\eta^N-1|=\sqrt3\). Otherwise choose the principal logarithm of
\(\eta\) and \(l\in\Z\) such that
\(\Lambda=N\log\eta-2l\log(-1)\) has magnitude at most \(\pi\), with
\(\log(-1)=i\pi\). This form is nonzero, and \(|2l|\le N+1\).
The two-logarithm theorem of Baker and W\"ustholz \cite{bakerwustholz}
gives the explicit weaker bound
\[
 \log|\Lambda|>
  -C_{\rm BW}\,(\log H+\pi)\,\pi\,\log(2N+2),
 \qquad C_{\rm BW}=18\cdot3!\cdot2^3\cdot64^4\log 8 .
\]
Indeed the degree is two, the two logarithmic height parameters may be
bounded by \(\log H+\pi\) and \(\pi\), and the integer coefficients by
\(2N+2\). Since \(|\eta^N-1|\ge2|\Lambda|/\pi\), both cases give
\(|\eta^N-1|\ge\exp[-O(\log(2H)\log(2n))]\).
For every \(N\)-th root \(u\), the difference of \(N\)-th powers yields
\(|u-\eta^{\pm1}|\ge|\eta^N-1|/N\). Thus
\[
       |u+u^{-1}-s|
       =|u-\eta|\,|u-\eta^{-1}|
       \ge (|\eta^N-1|/N)^2 .
\]
Combining this with \((*)\) bounds \(k\) by
\(O(\log(2H)\log(2n))\), as required.
\end{proof}

In degree eight, \(g=3+2X+2X^2\) has squared length 17. Independent
exact sphere enumeration gives squared minimum nine, attained by a
multiplier with five nonzero coefficients. For that word the recurrence
at depth six gives 64 paths. Direct rational summation gives
\(\mathbb E\|Q(X)gx\|^2=50571/1024\), and all 64 paths satisfy the
two-term endpoint identity above. This finite check uses a shorter tree
than the worst-case bound.

\subsection{One dominant coefficient suffices in any support size}
\label{sec:dominant-svp}

Suppose a coefficient of \(g\) has magnitude \(A\) at least the sum of
the magnitudes of all its other coefficients. There can be arbitrarily
many of them, and equality is allowed. A signed rotation puts the
dominant term at the constant coefficient, with positive sign. Write
\[
 g/A=1-\sum_i p_i U_i,\qquad p_i>0,\quad
 \delta=1-\sum_i p_i\ge0,
\]
where the \(U_i\) are signed nonconstant powers of \(X\). Draw an
element \(F\) from the list \(1-U_i\) with respective probabilities
\(p_i\), taking \(F=1\) with the remaining probability \(\delta\).
Every listed element is nonzero in the field \(\Q[X]/(X^n+1)\).

\begin{proposition}\label{prop:dominant-svp}
For a supplied nonzero rational generator with a dominant coefficient,
a deterministic algorithm lists the entire shortest shell in polynomial
bit time, uniformly in its coefficients, positions and degree.
\end{proposition}

\begin{proof}
At each complex embedding, writing \(u_i\) for the value of \(U_i\),
\[
 \mathbb E|F|^2=\delta+\sum_i p_i|1-u_i|^2
               =2\operatorname{Re}(g/A)-\delta\le 2|g|/A.
\]
Let \(F'\) be an independent draw. The coefficient norm squared is
the average of squared absolute values over the embeddings, by
orthogonality of the powers of \(X\). Consequently
\[
 \mathbb E\|FF'x\|^2\le 4\|gx\|^2/A^2.
\]
The incumbent \(g\) has squared norm at most \(2A^2\). For each
shortest \(gx\) there is therefore a pair in the list for which
the nonzero integral word \(y=FF'x\) has squared norm at most eight.
Try all pairs and all such \(y\), form \(y/(FF')\) by rational linear
algebra, and retain it if its coefficients are integers. Evaluate each
retained word in the original metric and keep all minimizers.
There are at most \(n^2\) pairs of positive-probability choices and
\((2n+1)^8\) words, since an integer vector of squared norm at most
eight is a sum of at most eight signed coordinate vectors. The
probabilities serve only to prove coverage. The algorithm uses exact
rational arithmetic of polynomial bit length.
\end{proof}

The supplied generator itself can miss the minimum. In degrees
\(n\ge4\) take \(g=2-X-X^{-1}=(1-X)(1-X^{-1})\), of squared length
six. Both \(1-X\) and \(1+X\) generate the same ideal: their quotients
are given by the same evaluation map to \(\mathbb F_2\). Thus
\(gR=(1-X^2)R\) has a vector of squared length two, and its
properness excludes the signed monomials of squared length one.

\subsection{Arbitrary coefficient heights at all but one orbit of placements}
\label{sec:trinomial-placements}

Even without a height bound, at most one orbit of placements can escape
the quasipolynomial estimate for fixed coefficient magnitudes. Normalize
as in Theorem~\ref{thm:trinomial-svp} and fix \(A\ge B\ge C>0\).
A placement is the ordered pair of signed powers \((U,V)\), with
\(1,U,V\) in distinct coefficient positions. The Galois group acts by
simultaneously raising \(U,V\) to an odd power. For \(A\ge B+C\) all
placements are already covered by Proposition~\ref{prop:dominant-svp}.
In the strict triangle case, outside at most one orbit,
\(\min_\sigma |\sigma(g)|\ge A/(4n^2)\).
Theorem~\ref{thm:trinomial-svp} then gives deterministic classical time
\(\exp(O(\log^2(2n)))\operatorname{poly}(\beta)\) for a supplied
generator of arbitrary height.

Write \(\epsilon=1/(4n^2)\). In a bad embedding put
\(u=\sigma(U),v=\sigma(V)\), so \(|A+Bu+Cv|<\epsilon A\).
Both \(u,v\) are nonreal \(2n\)-th roots. Hence
\(B>A/2\) and \(|A+Bu|\ge B|\operatorname{Im}u|\ge A/n\), using
\(\sin(\pi/n)\ge2/n\). In particular \(C>A/(2n)\).
For any bad pair, inequality \((*)\) in the theorem gives
\[
 \left|u+u^{-1}-\frac{C^2-A^2-B^2}{AB}\right|<6\epsilon .
\]
Distinct values \(2\cos(j\pi/n)\), \(0\le j\le n\), differ by
at least \(4\sin^2(\pi/(2n))\ge4/n^2>12\epsilon\).
Thus the trace selects \(u\) up to complex conjugation. Conjugate a
second bad pair if necessary to give it the same \(u\). Its other
component \(v'\) then satisfies \(C|v-v'|<2\epsilon A\), so
\(|v-v'|<4n\epsilon=1/n\). Distinct \(2n\)-th roots are separated
by at least \(2\sin(\pi/(2n))\ge2/n\). Hence \(v=v'\). Pulling the
pair back under all embeddings gives at most one Galois orbit.

\subsection{Three digits suffice for hardness in the coupled strings}
\label{sec:sparse-multiplier}

The triangular grid also gives a sparse multiplier for the two strings in
Theorem~\ref{thm:two-strings}. In each of its three modulus families,
decision-CVP is NP-complete even when the unit multiplier has the form
\[
                         A=1+b^2+b^{2h}.
\]
We allow signed rational targets here. On these same graphs the word
with one input bit and its three output bits has squared length four.
Enumerating the integer vectors through that bound solves ordinary SVP
in polynomial time, even for a variable base when the three positions
are available.

\begin{proof}
Use a nonempty triangular grid mask \(S\subset[0,s]^2\) as above.
Put \(V=\{(0,0),(1,0),(0,1)\}\). Two distinct translates of \(V\)
by marked sites overlap exactly when those sites are neighbors.
Take \(n\) to be the least power of two at least \(64(s+1)^2\)
and set \(m=n/2\). For \(q=2^n\) take \(h=4(s+1)\) so that the
expanded grid \([0,s+1]^2\) embeds by \(t(i,j)=i+hj\) in
\([0,m)\). The multiplier is odd.

For either odd modulus, choose \(2\le h<m\) so that \(A\) is a
unit modulo \(q\) and \(t(i,j)\bmod m\) is injective on the same
expanded grid. These are polynomial-time tests. A collision requires
\(u+hv=0\bmod m\), with \(|u|,|v|\le s+1\) and \(v\ne0\).
Negate the relation if necessary so \(1\le v\le s+1\).
For fixed \(v\) put \(c=\gcd(v,m)\). Only multiples of \(c\)
can occur as \(u\), and each rules out \(c\) slopes. Thus this
\(v\) forbids at most \(2(s+1)+c\le3(s+1)\) choices. Summing
gives at most \(3(s+1)^2\) bad slopes. Every prime dividing
\(q\) gives \(b\) order \(2n\), as in Theorem~\ref{thm:two-strings};
thus \(b^2\) has order \(n\), and each prime rules out at most one
choice with \(A=0\) modulo that prime. There are fewer than \(n/4\)
such primes, since each is at least \(2n+1\) and \(q\le3^n\).
At least one permissible \(h\) remains. Use the first one so that
the lattice depends only on the box size.

Write \(t(z)=a(z)m+j(z)\) with \(0\le j(z)<m\), and put
\(\sigma(z)=(-1)^{a(z)}\). In the nonwrapping case all signs
are positive. For \(z\in S\) take input target
\(\sigma(z)(1/2+\epsilon)\) at digit \(2j(z)\), where
\(\epsilon=1/(16|S|)\). For \(z\in S+V\) take output target
\(\sigma(z)/2\) at digit \(2j(z)\). Set every other target digit
to zero.

Let \(C_0\) be the squared distance of the zero word. Relative to this
incumbent only a selected input bit can save anything, at most
\(2\epsilon\) per site. A nonzero digit at an unmarked position or a
digit outside \(\{0,\sigma(z)\}\) at a marked position costs at
least one extra unit there. Thus every optimum uses only the
indicated signed bits, since the total possible saving is at most
\(1/8\).

Each selected input bit has three translates under multiplication by
\(A\). At an output site \(z\), each contribution has sign
\(\sigma(z)\): for an odd modulus, crossing a period uses
\(b^{2m}=-1\bmod q\). The grid embedding is injective, so no
other sites are identified. Subtract the allowed output from the
translated input. Its evaluation in radix \(b^2\) now has
coefficients of absolute value at most three, including after a
collision. For the odd moduli its absolute value is at most
\(3(b^n-1)/(b^2-1)<q\). For \(q=2^n\) the same estimate gives
\(2^n-1<q\). Hence the congruence makes this integer zero.
Reduction successively modulo \(b^2\) forces every coefficient to
vanish, since \(b^2\ge4\). Thus at most one selected bit covers
each output site, which is precisely independence of the selected
set \(U\). Conversely every independent set gives a feasible output.
Its squared cost is \(C_0-2\epsilon|U|\). Comparing with
\(C_0-2\epsilon k\) decides whether \(\alpha(S)\ge k\).
All dimensions and bit lengths are polynomial.
\end{proof}

An exhaustive check of the 63 nonempty masks of a two-by-three grid
found the predicted optimum for every mask in all three modulus
families. The tests included sites with negative sign after wrapping
and sites receiving three contributions. On a separate 32-coordinate
example, direct enumeration of signed integer vectors gave squared
distance \(897/512\) and two closest points in each modulus family.

\section{Exact checks for power gadgets}

The reference implementation takes \(n,b,q,t,s\). It returns a lattice point, its squared distance, the multiplicity of the optimum, and the numbers of layers and transitions priced. All comparisons use integers or rational numbers. For every \(1\le n\le5\), \(2\le b\le4\), and \(2\le q\le10\), a second solver maintained a table over all \(q\) residues, independently of the hyperplane construction. The two solvers agreed on 135 shortest-vector instances and 3,240 affine closest-vector instances, of which 729 had ties. Targets included half integers, unequal denominators, and translations by 79-digit integers.

The nearest hyperplane need not contain a closest lattice point. The table gives two binary examples with \(t_i=((7i^2+5i+8)\bmod19-9)/11\), where the remainder is taken before subtracting nine. A layer number \(\ell\) denotes the equality \(M=s+\ell q\).
\[
\begin{array}{rrrrrr}
\toprule
 n&q&s&\text{nearest layer}&\text{winning layer}&\text{squared distance}\\
\midrule
12&3329&14&1&0&28/11\\
14&12289&3679&0&-1&311/121\\
\bottomrule
\end{array}
\]
Enumerating every integer point at squared distance at most three from the target gave respectively 1,056 and 1,253 points before testing the congruence. Both searches confirmed a unique optimum in the indicated layer.

At length 256 and odd modulus \(2^{256}-189\), a seeded rational target used 10 layers and 63,600 transitions. At length 512 and even modulus \(2^{512}-2^{128}-2\), another target used 14 layers and 178,640 transitions. We checked the returned words' congruences and squared distances directly. Exhaustive comparison was confined to the smaller cases.

For the tensor calculation take \(D\) generated by \((2,0)\) and \((1,2)\). The implementation used all 36 classes modulo \(6D\) at each digit and an outer list bounded by a feasible squared cost. At \((n,q)=(2,5)\) there were two closest points at squared distance five in different layers. At \((3,11)\) two closest points at the same squared distance belonged to one layer. At \((3,7)\) the squared distance was \(240547/58800\), attained once. Enumeration of the original physical coordinates confirmed the distances, counts and winning layers.

\ifdefined\UnifiedDecoding\else
\paragraph{Connection with cyclotomic ideals.}
When \(n\) is a power of two and \(b^n=-1\bmod q\), evaluation at \(b\) is a ring homomorphism from \(\Z[X]/(X^n+1)\) to \(\Z/q\Z\), and its kernel is exactly \(L_0\). For example \(q=b^n+1\) gives an ideal of exponential index at fixed \(b\) in every such degree. Most evaluation roots of an arbitrary split prime are supplied simply as residues modulo the prime. The bound of Theorem~\ref{thm:scalar} uses the integer size of the powers, and a general residue need not yield a short list of hyperplanes. A uniform quasipolynomial bound for exact SVP on unrestricted fixed-rank dyadic cyclotomic modules remains open.
\fi

\section{One lattice seen both ways}
Take a power of two \(n\ge2\), an integer \(b\ge2\), and \(q=b^n+1\).
Put \(R=\Z[X]/(X^n+1)\) and let \(\zeta\) be the class of \(X\). Here we use \(n\) digits, one fewer than the standard length for this modulus.
Evaluation at \(b\) induces an isomorphism
\[
                 R/(b-\zeta)R \ \simeq\ \Z/q\Z .
\]
Indeed, setting \(X=b\) in the presentation leaves the single integer
relation \(b^n+1=0\). Thus the gadget with residue zero is exactly
the ideal \((b-\zeta)R\) in the same Euclidean coefficient coordinates.

In the original digits, every interior cut has all \(q\) partial
residues. Each nonempty side contains a power of \(b\), a unit modulo
\(q\), and can attain any prescribed residue. For the same target and
ideal one can use at most six carry values per site. Let \(U\) be the
signed shift given by multiplication by \(\zeta\), put \(B=bI-U\),
and take \(u=s e_0\) for residue \(s\). A word is
\(u+Bz\) for an integer vector \(z\). Its continuous center in these
coordinates is \(c=B^{-1}(t-u)\). Comparing an optimum with \(z\pm e_i\)
gives \(\|B^{\mathsf T}B(z-c)\|_\infty\le(b^2+1)/2\).
The diagonal is \(b^2+1\), and the absolute off-diagonal row sum is
at most \(2b\). The argument of Lemma~\ref{lem:box} gives
\(\|z-c\|_\infty\le5/2\). Each squared digit error depends only on
two consecutive carries, including the signed wrap at the end.
Fixing the closing carry and running the chain therefore costs \(O(n)\)
arithmetic operations. The center itself takes \(O(n)\) operations by
solving the first-order cyclic recurrence. For \(b=2\) the original
residue table grows as \(2^n+1\).

For a general ideal such a binomial basis need not be available.
The next construction starts with the basis the reader is given and
computes the number of residue classes at every block boundary.

\section{Which ideals can we decode?}
Suppose an integer vector must satisfy a congruence modulo \(p\). To find the closest admissible vector to a target, one can read the coordinates in order and keep the cheapest partial answer for each of the \(p\) possible sums. A single prime ideal can impose many such congruences. The naive table then has one entry for every element of the whole residue field. Our starting question is how many of those entries can still matter halfway through the calculation.

Let \(n\ge2\) be a power of two and put
\[
  \zeta=e^{\pi i/n},\qquad R=\Z[\zeta]=\Z[X]/(X^n+1),\qquad K=\Q(\zeta).
\]
An ideal is a lattice of coefficient vectors closed under the signed shift given by multiplication by \(X\). We allow any full fractional ideal, given by a rational basis in these coordinates. The squared length of \(x=\sum_{j<n}x_j\zeta^j\) is \(q(x)=\sum_{j<n}x_j^2\). It also equals \(\Tr_{K/\Q}(x\bar x)/n\) because \(\Tr(\zeta^{i-j})=0\) when \(0<|i-j|<n\). The shortest vector problem (SVP) asks for a shortest nonzero vector. The closest vector problem (CVP) asks for a point minimizing \(q(x-t)\) for the given rational target \(t\). Throughout, \(\beta\) is the bit length of the basis and target. Quasipolynomial means \(\exp((\log\beta)^{O(1)})\).

Each fractional ideal has a unique product expansion in prime ideals, with signed integer exponents. The exponent \(v_P(I)\) records how many copies of \(P\) occur. A negative exponent means an inverse ideal. For an integral ideal its norm is its index in the ring. A prime over the ordinary prime \(p\) has norm \(p^f\), where \(f\) is its residue degree. To compare two fractional ideals it suffices to compare every prime exponent. Working locally at \(p\) means testing only the exponents over \(p\). An ideal \(J\) in a smaller field gives the ideal \(JR\) generated by its elements in \(R\); we say it \emph{extends} to \(JR\). Such an extension is easy to recognize geometrically in the standard subfields because its coefficient vectors are independent copies of \(J\). The next theorem allows additional congruences to link all the copies.
\begin{theorem}\label{thm:ideal-product}
Let \(d\mid n\), \(E=\Q(\zeta^{n/d})\), and \(\pi=1-\zeta\). Suppose the input ideal can be written as
\[
 I=\pi^a(JR)\prod_P P^{b_P},\qquad X=\prod_P p(P)^{|b_P|},
\]
where \(J\) is any fractional ideal of \(E\), \(a\in\Z\), and each \(P\) lies over an odd rational prime \(p(P)\). One shortest vector or one closest vector can be found deterministically in \(2^{O(d)}X^{O(1)}\poly(\beta)\) bit operations. The input basis suffices. A polynomial-time calculation gives a running-time parameter for every \(d\) before decoding begins.
\end{theorem}

A prime ideal over \(p\) and its inverse both take \(p^{O(1)}\poly(\beta)\) time, for every splitting type. A fixed number of factors over primes of size \(n^{O(1)}\) takes polynomial time. With \(O(\log n)\) such factors, counted with multiplicity, the time is \(\exp(O(\log^2 n))\poly(\beta)\). In the last statement one may also multiply by \emph{any} ideal extended from degree \(O(\log^2 n)\) and any signed power of \(\pi\). The factors may overlap at the same prime.

One can describe a large class using rational primes alone. In degrees \(n\ge32\), allow arbitrary signed powers of every prime ideal above every odd \(p\) except
\[
                       p\equiv 1,31,63\pmod {64}.
\]
This is the degree-16 parent test. A degree-32 parent also covers the entire
class \(31\bmod64\). The degree-64 test covers 125 of the 128 odd classes
modulo 256. In each case the permitted primes have unrestricted size and
multiplicity. Add any power at two and further odd factors of cost \(X\).
Decoding takes \(X^{O(1)}\poly(\beta)\) at these fixed parent degrees.
For example, at \(n=1024\) one additional prime over \(12289\) breaks
the stabilizer of a product from the 29 classes and costs only \(12289\)
in \(X\). Section~\ref{sec:cost} proves the congruence criterion.

\paragraph{What earlier algorithms give.}
Pan, Xu, Wadleigh and Cheng descend a prime ideal to a smaller field and also treat ideals extended from one common subfield. Their statements include CVP \cite[Theorems 5 and 6, Remarks 4 and 6]{pan}. Porter, Mendelsohn and Ling develop common-subfield descent in more general cyclotomic fields \cite{porter}. The families above with no exceptional factors and no ramified remainder include the corresponding common standard-subfield cases in the dyadic tower. A single split check modulo \(p\) can also be decoded by the classical dynamic program on \(p\) partial sums \cite{forney}. The question here is what to do when one prime needs a large subfield, another needs a different grouping of coordinates, and the joint quotient is too large to list. One order of the coefficients makes all the local partitions contiguous. For each prime only the unfinished part of a single group of coefficients can contribute to the state. The binary condition at two admits an exact recursion in the same order.

Prime ideals and their inverses occur in worst-case to average-case reductions for ideal SVP \cite{felderhoff}. Those distributions use \emph{absolute ideal norm}. Our guarantee uses rational prime sizes and the variation of valuations. The two parameters differ already for a prime ideal of residue degree \(f\), whose norm is \(p^f\). Occurrence in a particular cryptographic distribution requires a separate argument. Liu, Feng and Pan prove that unrestricted exact decision-CVP is NP-complete even for principal ideals in this coefficient metric \cite{liu}. A uniform quasipolynomial bound for exact SVP on unrestricted fixed-rank dyadic cyclotomic modules remains open. Even on a single completely split prime of size \(2^{\Theta(n)}\), the algorithm below gives only an exponential worst-case bound.

\section{The algorithm from an ideal basis}\label{sec:profile}

Fix the block dimension \(d\mid n\). Write \(e=n/d\), \(\xi=\zeta^e\), \(E=\Q(\xi)\), \(S=\Z[\xi]\) and \(\rho=1-\xi\). When \(d=1\) these conventions give \(S=\Z\), \(\rho=2\). Sorting the power basis by its exponent modulo \(e\) writes each element uniquely as
\[
          x=\sum_{j=0}^{e-1}\zeta^j x_j,\qquad x_j\in E,\qquad
          q(x)=\sum_{j=0}^{e-1}q_E(x_j).
\]
Here \(q_E\) is the sum of the squares of the \(d\) coefficients in \(S\)'s power basis. These are orthogonal groups of coordinates, yet membership in \(I\) usually couples them.

\paragraph{What to do with the prime above two.}
The polynomials \(X^n+1\) and \(X^d+1\) become Eisenstein at two after the substitution \(X\mapsto X+1\). Thus two is totally ramified, \(\pi\) and \(\rho\) generate the respective primes, and \(\rho R=\pi^e R\). If \(B\) is the rational column basis of \(I\), the number
\[
        r=v_2(|\det B|)\bmod e,\qquad 0\le r<e,
\]
is the residue of its exponent at \(\pi\), since this prime has residue field \(\F_2\). Form \(V=\pi^{-r}I\). Project its columns onto the coefficient block \(j=0\), and let \(A\) be their integer span in \(E\). This is an \(S\)-ideal because projection commutes with \(S\). Multiplication by \(\zeta\) permutes the block projections of \(V\), with the \(S\)-unit \(\xi\) at the wrap. Hence every projection is \(A\), and \(V\subseteq AR=\bigoplus_j\zeta^j A\).

\begin{lemma}\label{lem:binary-separation}
The index of \(V\) in \(AR\) is odd, and \(I=V\cap\pi^r AR\).
\end{lemma}
\begin{proof}
At two the exponent of \(V\) is \(e k\) for some integer \(k\). There \(V=\rho^kR\), and its block projection is \(\rho^k S\), with all three lattices understood locally. This follows also by expressing a basis of \(\rho^kR\) in the displayed direct sum. Localizing a projection commutes with taking its image. Thus \(V\) and \(AR\) coincide at two. At every odd prime \(\pi\) is a unit and \(V\subseteq AR\). The two sides of the claimed equality are equal after localization everywhere, which proves it.
\end{proof}

\paragraph{How much must pass through a cut?}
Order the \(e\) blocks by reversing the \(\log_2 e\) binary digits of \(j\) and sorting the resulting integers. For \(e=8\) the order is \(0,4,2,6,1,5,3,7\). At any cut let \(U_-,U_+\) denote the spans of the blocks on its two sides. For a fractional lattice \(L\) define
\[
  C(L)=L/\big((L\cap U_-)\oplus(L\cap U_+)\big),\qquad
  W_d(I)=\max_{\text{block cuts}} |C(V)|.
\]
Include the two endpoint cuts, of size one. All quantities in this formula come from the input basis. Hermite normal form computes sums, images and integer kernels of lattice maps after common denominators are cleared. Smith normal form computes the order of a finite lattice quotient from its invariant factors. These operations have polynomial bit cost. In particular one can compute every \(W_d(I)\) without generating any elements of a large quotient.

\begin{theorem}\label{thm:profile}
For every fractional \(R\)-ideal the deterministic cost at degree \(d\) is
\[
                   2^{O(d)}\, e W_d(I)^3\poly(\beta).
\]
It returns an exact SVP or CVP witness. In particular \(d,\log W_d(I)=O((\log\beta)^c)\) for any fixed \(c\) is a directly testable sufficient condition for quasipolynomial time. All \(1+\log_2 n\) choices of \(d\) may be run in parallel or interleaved to obtain the best bound.
\end{theorem}

\begin{proof}
Take the finite additive quotient \(T=AR/V\) and let \(\varphi:AR\to T\) be the quotient map. A partial word to the left of a cut can be completed to a vector of \(V\) exactly when its image lies in
\[
             \mathcal S=\varphi(AR\cap U_-)\cap\varphi(AR\cap U_+).
\]
The sign of the completing suffix is immaterial for the subgroup. Sending a vector of \(V\) to the image of its prefix gives a surjection onto \(\mathcal S\) with kernel \((V\cap U_-)\oplus(V\cap U_+)\). Thus the group just computed is the set of states we need. Two prefixes in the same state admit identical suffixes. To construct the representatives, intersect the two lattices \((AR\cap U_\pm)+V\) and take the quotient by \(V\) using Smith form. Only this last quotient has to be enumerated.

\emph{Price a single block.}
A transition from state \(s\) to state \(s'\) in block \(j\) uses a coefficient \(z\in A\) satisfying \(\varphi(\zeta^j z)=s'-s\). Fix also the residue \(b\) of \(z\) in \(A/\rho A\simeq\F_2\). This quotient has order two because multiplication by \(\rho=1-\xi\) has determinant \(\mathrm N_{E/\Q}(1-\xi)=2\) on any rational basis, obtained by evaluating \(X^d+1\) at one. These are linear congruences on a basis of \(A\). Their solutions are empty or a translate of the full lattice \(\{z\in\rho A:\zeta^j z\in V\}\). In the latter case solve exact degree-\(d\) CVP for that translate and the projected target. Its rational coefficient basis and target suffice for the deterministic \(2^{O(d)}\poly(\beta)\) exact lattice algorithm of Micciancio and Voulgaris \cite{mv}. Retain one minimizing block and its cost. For SVP take target zero and keep separate entries for a zero and a nonzero block. When a translate contains zero it is the lattice itself, where the best nonzero choice is given by degree-\(d\) SVP.

\emph{Enforce the remaining binary condition.}
In \(AR/\rho AR\) the \(e\) residues just recorded form a word in \(\F_2[X]/(X^e+1)\). Indeed, multiplication by \(\zeta\) shifts them cyclically, with wrap factor \(\xi=1\bmod\rho\). The image of \(\pi^r AR\) is the ideal generated by \((1+X)^r\). Since \(\rho AR=\pi^e AR\subseteq\pi^r AR\), testing this binary word suffices.

For length \(N=2h\), write a word as \(u+X^h v=(u+v)+(1+X)^h v\), with \(u,v\) of degree less than \(h\). If \(r\le h\), it suffices to apply the length-\(h\) divisibility test with exponent \(r\) to \(u+v\). If \(r>h\), first \(u=v\), then the exponent on \(v\) is \(r-h\). In bit-reversed order each pair of positions \(j,j+h\) is adjacent and the resulting positions are in bit-reversed order again. For fixed outer states and a proposed new bit, minimize the sum of the two child costs over their shared middle state and over their two bits subject to this rule. Concatenation preserves the transitions, so induction gives the least cost on each interval. At length one require zero if the remaining exponent is one and allow either bit otherwise. The outer states are zero. For SVP carry the logical OR of the nonzero flags and require it at the end. Following the stored choices returns the original coefficient vector, with no nonisometric rescaling of the target.

There are \(O(eW_d^2)\) leaf pairs and \(O(eW_d^3)\) triples at the joins. Periods, targets and branch costs have polynomial bit length by integer determinant bounds and a common denominator for the rational input. The binary recursion is the classical recursion for repeated-root codes \cite{salagean,lauder}. Its two boundary states here enforce the odd-index lattice on the same vector.
\end{proof}

\section{An arithmetic bound for the measured width}\label{sec:cost}

Let \(\mathfrak q\) run through the odd prime ideals of \(S\). For each one, take all exponents \(v_P(I)\) at primes of \(R\) over \(\mathfrak q\), including zeros. Let \(m_{\mathfrak q}\) be a median of this finite list. Define
\[
  \Delta_d(I)=
    \sum_{\mathfrak q\ {\rm odd}}\log p(\mathfrak q)
       \sum_{P\mid\mathfrak q}|v_P(I)-m_{\mathfrak q}|.
\]
Here and below logarithms inside exponential bounds are natural. If three primes over \(\mathfrak q\) have a common exponent \(k\) and a fourth has exponent \(k+1\), the entire group contributes \(\log p(\mathfrak q)\), for every integer \(k\). In general \(\Delta_d(I)\) is exactly the least \(\log X\) possible in Theorem~\ref{thm:ideal-product} at this \(d\). Indeed, extension from \(S\) adds a common exponent at every prime over an odd \(\mathfrak q\), and a median minimizes the sum of absolute differences. At two the free exponent \(a\) accounts for the remainder. These medians explain the running time; computing them is unnecessary.

\begin{proposition}\label{prop:median}
At every \(d\), \(\log W_d(I)\le 2\Delta_d(I)\). Consequently the deterministic cost is \(\exp(O(d+\Delta_d(I)))\poly(\beta)\).
\end{proposition}

\begin{proof}
First recall the local subfields used in prime-ideal descent \cite{pan}. Write \(2n=2^\ell\). For an odd rational prime \(p\), put
\[
 t_p=\begin{cases}
  \min(\ell,v_2(p-1)), &p=1\bmod 4,\\
  \min(\ell,1+v_2(p+1)), &p=3\bmod 4,
 \end{cases}
 \quad h_p=2^{\ell-t_p},\quad S_p=\Z[\zeta^{h_p}].
\]
At conductor \(2^{t_p}\), \(p\) has residue degree \(f_p\le2\). Indeed the roots of the cyclotomic polynomial are the primitive roots of that order, and Frobenius acts by raising them to \(p\). Above this conductor the multiplicative order of \(p\) doubles at every step. For \(p=1\bmod4\), successive squaring increases \(v_2(p^{2^j}-1)\) by one each time. For \(p=3\bmod4\), start with \(v_2(p^2-1)=1+v_2(p+1)\) and apply the same argument. The total increase of residue degree equals the relative field degree \(h_p\). Thus each prime \(Q_P=P\cap S_p\) above \(p\) has just one extension \(P=Q_PR\), and \(|S_p/Q_P|=p^{f_p}\).

Take an \(S\)-ideal \(B\) whose odd valuations are the chosen medians and whose valuation above two is \((v_\pi(I)-r)/e\). The ideal \(H=V/(BR)\) has trivial valuation at two and odd valuations \(c_P=v_P(I)-m_{P\cap S}\). For a block cut, \(C(V)\) and \(C(H)\) have the same order. To see this, work at a rational prime \(p\), allowing denominators prime to \(p\). The ideal \(B\) has a single generator over \(S\otimes\Z_p\), a product of discrete valuation rings. Multiplication by that generator identifies the localizations of \(H\) and \(V\) and preserves each block space \(\zeta^j E\otimes\Q_p\). Taking the intersection with a support space means taking the kernel of a coordinate projection, which commutes with localization. Therefore the \(p\)-parts of the cut groups agree for every \(p\). This argument also works when \(B\) and \(H\) share a prime.

It remains to bound the \(p\)-part for \(H\). In \(S_p\) put
\[
     U=\prod_{P\mid p}Q_P^{\max(c_P,0)},\qquad
     D=\prod_{P\mid p}Q_P^{\max(-c_P,0)},\qquad J=UD^{-1}.
\]
At \(p\), \(H\) agrees with \(JR\). This last ideal is a direct sum of the \(h_p\) lattices \(\zeta^i J\) supported on exponents congruent to \(i\bmod h_p\). Reverse all the bits of a full coefficient exponent. The low bits specifying any congruence class modulo a power of two now come first. Thus each of these \(h_p\) supports is an interval. The cut after any of our degree-\(d\) blocks is a cut in this same full order. At most one of the \(h_p\) intervals can meet both sides. For that interval,
\[
      |C(J)|\le[J:U]\,|C(U)|\le {\rm N}(D)\,{\rm N}(U)
            =p^{\,f_p\sum_{P\mid p}|c_P|}.
\]
The first inequality follows by using the supported sublattices of \(U\subset J\) in the denominator. The second follows because the prefix of a word of the integral ideal \(U\), taken modulo \(U\), embeds its cut group into \(S_p/U\). Norms here are indices in \(S_p\). The other intervals contribute one. Multiplying over the odd primes proves the sharper inequality
\[
     \log W_d(I)\le \sum_{p\ {\rm odd}} f_p\log p\sum_{P\mid p}|c_P|.
\]
There is no contribution at two by Lemma~\ref{lem:binary-separation}. Since \(f_p\le2\), this proves the proposition. In the decomposition of Theorem~\ref{thm:ideal-product}, the exponents of the proposed subfield ideal \(J\) are possible trial medians. Their total deviation is \(\log X\), so the minimizing medians give \(\Delta_d(I)\le\log X\). Applying Theorem~\ref{thm:profile} gives the claimed bit bound.
\end{proof}

\paragraph{Reading the congruence criterion.}
For \(2\le d<n\), the local ring \(S_p\) is contained in \(E\) whenever \(p\not\equiv1\bmod 4d\) and \(p\not\equiv-1\bmod 2d\), by the formula for \(t_p\). Each prime over such a \(p\) is extended from \(E\), so it contributes zero to \(\Delta_d\) whatever its exponent. There are \(2d-3\) allowed odd classes out of \(2d\) modulo \(4d\). Taking \(d=16\) proves the assertion in the introduction. Taking \(d\) of order \(\log n\) permits a fraction \(1-O(1/\log n)\) of rational congruence classes at polynomial cost for the descended part. At the exceptional primes the valuation formula still allows arbitrary shared exponents.

\paragraph{All subsets of primes above one split prime.}
Write \(R=O_K\), let \(E\) be the standard subfield of degree \(2\le d<n\),
and fix \(P\) above a completely split rational prime \(p\).
Suppose \((f)=PJR\) for a fractional ideal \(J\) of \(E\), with
\(\big||\sigma f|^2/|N_{K/\mathbb Q} f|^{2/n}-1\big|\le 2^{-n-6}\)
at every embedding.
For every subset \(S\) of the Galois group, the coefficient basis of
\(I=\prod_{\sigma\in S}\sigma P\) suffices to recover all shortest words
and the complete ball about any rational target through squared radius
\(\eta\mu(I)\), for every fixed rational \(\eta\ge0\), in deterministic
\(n^{O_\eta(1)}2^{O_\eta(d)}\poly(\beta)\) time per ideal.
Indeed \(I=cAR\) with \(c=\prod_{\sigma\in S}\sigma f\) and
\(A=\prod_{\sigma\in S}(\sigma J)^{-1}\).
For a generator \(\tau\) of \(\operatorname{Gal}(K/E)\), put \(D=I/\tau I\).
Let \(t=c/\tau c\), so \(D=tR\). The hypothesis forces each
conjugate of \(t\bar t\) within \(4n2^{-n-6}\) of one. Each is a
product of at most \(n\) ratios of two numbers in
\([1-2^{-n-6},1+2^{-n-6}]\). In the real lattice
\(U=(D\bar D)\cap K^+\) every nonzero element has length at least
one. Indeed \(N(D\bar D)=1\); if \(b\in U\) is nonzero, then
\((b)\subseteq D\bar D\) gives \(|N(b)|\ge1\). The arithmetic and
geometric mean inequality gives the length bound in coefficient norm.
In a \(3/4\)-LLL-reduced basis of this rank-\(n/2\) lattice, every
Gram--Schmidt length is at least \(2^{-(n/2-1)/2}\) times the shortest
length. This follows by iterating the LLL inequality between adjacent
squared Gram--Schmidt lengths, starting at the first basis vector.
The above error is less than half this lower bound, so successive
nearest-integer rounding at target \(1\) returns \(t\bar t\).

For its return \(b\), check total positivity and \(bR=D\bar D\).
\href{https://arxiv.org/pdf/1706.07373\#page=2}{Lenstra and Silverberg,
Theorem~1.3} then decides in deterministic polynomial time whether
\(D=uR\) with \(u\bar u=b\), and supplies one such \(u\) if it exists.
Its associates with this absolute square differ by the \(2n\) roots
of unity. For each of those choices solve \(w=u\tau w\) by rational
linear algebra. For the true choice \(w=c\) is a solution, and the
ratio of any two nonzero solutions lies in \(E\). Check from the
basis that \(I=w A'R\), with \(A'=(I/w)\cap E\), and verify that
the ratios between the largest and smallest conjugates of \(w\bar w\)
above each embedding of \(E\) are bounded by \(C=2\).
The true choice passes because changing \(w\) by a scalar of \(E\)
rescales each fiber by a constant, and the original \(c\) is a
product of at most \(n\) factors with the displayed distortion.

Here is why the recovered coordinates give a complete list at an
arbitrary target. Average \(w\bar w\) over the embeddings above each
embedding of \(E\). The resulting metric on \(A'R\) is an orthogonal sum
of \(n/d\) copies of a rank-\(d\) lattice because the relative trace kills
the products between different powers of \(\zeta\). Call its squared
minimum \(\mu_0\). The measured bound on each fiber places the
original squared length, after multiplying back by \(w\), between
\(1/C\) and \(C\) times this reference length. A reference ball of
squared radius \(T\mu_0\), \(T=\eta C^2\), therefore contains the
entire requested physical ball after dividing the target by \(w\).
Use \(\eta=1\) at the origin first to compute the physical minimum.
Given a target, fix one nearest point in each reference block.
In any block where a candidate differs from that point, the triangle
inequality forces the candidate's squared distance from the target
block to be at least \(\mu_0/4\). At most \(\lfloor4T\rfloor\) blocks
can differ. Try their positions. In each, solve closest-vector problems
in the classes modulo \(1+\lfloor2\sqrt T\rfloor\) times the block
lattice. The distance between two distinct members of one class exceeds
the ball diameter. Thus the list includes every boundary point.
Multiply back by \(w\), compute the actual squared distances, and keep
precisely the points within the requested radius. For fixed \(T\) the
choices of positions cost a polynomial in \(n\), and the block
searches cost \(2^{O_T(d)}\poly(\beta)\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/STOPPING_THE_SCALAR_SEARCH_ON_AN_INVERSE_SPLIT_PRIME.md#all-masks-above-one-prepared-prime}{Construction at arbitrarily large primes.}

A separate density calculation concerns the frequency of shared
coordinates. Fix constants \(a>0\) and \(C,K_0>1\). It counts split
primes for which the lower ideal is integral with \(N_EJ\le e^{ad}\),
\(q(f)\le K_0p^{2/n}\), and the within-fiber distortion is at most
\(C\) for every subset product. For \(d=O(\log^2 n)\) the relative density among split primes in \([X,2X]\) is \(n^{-n}\exp(O_C(n))\), as \(X\to\infty\) at each fixed field before taking the limit in \(n\). The decoding
argument above is per ideal and uses no density estimate.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/dyadic-single-row/NARROW_ARCHIMEDEAN_SPLIT_PRIME_SAMPLING.md#density-of-one-chart-for-every-mask}{Prime distribution and density calculation.}

\section{Where the gain occurs}

\paragraph{An infinite family for which common descent stops.}
For each \(b\ge2\), put \(n=2^{2b-1}\). Choose primes \(p\equiv1+2^b\bmod 2^{b+1}\) and \(q\equiv1\bmod 2n\), both polynomial in \(n\). Linnik's theorem supplies them \cite{linnik}. Take any one prime \(P\) above \(p\) and any one prime \(Q\) above \(q\). Here \(p\ne q\). The residue degree of \(P\) is \(2^b\), while its local subfield in the proof of Proposition~\ref{prop:median} has degree \(2^{b-1}\). Thus both grow on the order of \(\sqrt n\). The index of \(PQ\) is \(p^{2^b}q\). With \(d=1\) and \(X=pq\), Theorem~\ref{thm:ideal-product} gives polynomial time, for every target.

The ideal \(PQ\) cannot even be similar as a Euclidean lattice to a coefficient-metric ideal extended from a proper subfield \(F\). If it were similar to \(JR\), its squared scale \(c\) would be rational, by evaluating on a pair of corresponding nonzero rational vectors. The Gram determinants would give
\[
             (p^{2^b}q)^2=c^n {\rm N}_{F/\Q}(J)^{2[K:F]}.
\]
The \(q\)-valuation on the left is two. On the right it is divisible by four since \(4\mid n\) and \([K:F]\) is even. This identifies a gain in the guaranteed algorithmic class without assuming a lower bound for other algorithms.

\paragraph{Products formed from random rational primes.}
Fix \(c>0\). Draw \(k=\lceil(\log n)^3\rceil\) independent rational primes uniformly from \([n^c,2n^c]\). Over each draw choose any one prime ideal with either sign. With probability \(1-n^{-\Omega_c(1)}\), their product admits deterministic decoding in \(\exp(O_c(\log^2 n))\poly(\beta)\) while failing to extend from the standard field of degree \(d\), where \(d\) is the first power of two at least \((\log n)^2\).

The three exceptional classes modulo \(4d\) have total probability \(3/(2d)+O_{c,A}((\log n)^{-A})\) for any fixed \(A\), by the Siegel--Walfisz theorem on primes in progressions \cite{sw}. Its uniformity applies since \(4d=O_c((\log(n^c))^2)\). The binomial count of exceptional draws has mean \(\Theta(\log n)\). The Chernoff inequalities put it between positive constant multiples of \(\log n\) with the stated probability. The probability of a repeated prime is \(O_c(k^2\log n/n^c)\). Each exceptional draw costs at most \(O_c(\log n)\) in \(\Delta_d\). It also prevents extension from this field when the primes are distinct. Indeed the relative Galois group consists of residues \(1\bmod 2d\), whereas the subgroup fixing the prime is generated by \(p\) modulo \(2n\). In the class \(p=1\bmod4d\), its powers miss \(1+2d\bmod4d\). In the other two exceptional classes, odd powers are \(-1\bmod 2d\) and even powers are \(1\bmod4d\). Thus the selected prime has a distinct conjugate above its contraction, with exponent zero. The same obstruction applies to every smaller standard field.

\paragraph{Sampling prime ideals by norm gives a different answer.}
For comparison take \(B=n^{cn}\) and sample uniformly from the prime ideals of \(R\) of absolute norm at most \(B\). All but a proportion \(O_c(n\log B/\sqrt B)\) lie over completely split \(p>\sqrt B\). Every other prime ideal here lies over some \(p\le\sqrt B\), with at most \(n\) choices over each. The total count is \(\gg B/\log B\), already from the \(n\) primes above each rational prime \(p\le B\) congruent to one modulo \(2n\). Siegel--Walfisz applies since \(2n=O_c(\log B)\). For a split prime \(P=(p,\zeta-\omega)\), any power-basis coefficient maps onto \(\F_p\) by evaluation at \(\omega\). Both sides of every interior block cut therefore give the entire syndrome group, and \(W_d(P)=p\) for every \(d<n\). At \(d=n\) the local problem has dimension \(n\). Thus the width criterion gives no typical quasipolynomial guarantee in this absolute-norm window. The exact complexity of these inputs remains open.

\section{Exact computations in ideals}\label{sec:checks}

\paragraph{One missing evaluation in a split fiber.}
Let \(n=kd\) be a power of two, \(k\ge2\), and let \(p\equiv1\bmod 2n\) be prime.
In the supplied coefficient basis impose the checks at all but one of the
\(k\) lifts of a root \(\alpha\) of order \(2d\). Write \(r\) for the omitted
root, \(r^k=\alpha\), and \(H=\{z\in\Z^d:z(\alpha)=0\bmod p\}\).
If its squared minimum \(\eta\) satisfies \(\eta<2k-1\), the entire shortest
shell is obtained by placing each shortest vector of \(H\) in each of the
\(k\) packets. This takes \(2^{O(d)}\poly(n,\beta)\) classical time, including
the original-coordinate output.

Indeed, write \(f(X)=\sum_{i<k}X^iz_i(X^k)\). Fourier inversion on the
fiber gives \(z_i(\alpha)=tr^{-i}\), where \(t=f(r)/k\bmod p\). For
\(t=0\) the packets form the orthogonal sum of \(k\) copies of \(H\).
For \(t\ne0\) all packets are nonzero. Their evaluations occupy distinct
cosets of \(\langle\alpha\rangle\), whereas every signed coordinate unit
evaluates into that subgroup. Thus at most one packet costs one and the
total squared length is at least \(2k-1\). To list the child shell, solve
one closest-vector problem in each nonzero class of \(H/2H\) in rank
\(d\) \cite{mv}, retaining both signs at the least squared length.
Two nonantipodal minima in the same class would have nonzero half-sum and
half-difference in \(H\) whose squared lengths add to \(\eta\).

This gives a complexity comparison with the syndrome table of
Theorem~\ref{thm:profile}. At any interior cut in packet order its
width for these \(k-1\) checks is exactly \(p\). The evaluation matrix has a one-dimensional
kernel generated by \((r^{-i})_{i<k}\), with every entry nonzero. Thus
the columns on either side of the cut are independent and their two
spans intersect in a line. Every value on that line is attainable since
each packet evaluation is surjective. For an infinite family, take
\(k=2^{2^j}\), \(d=\log_2 k\) and a fixed admissible integer Linnik exponent \(L\).
With \(M=2^{\lfloor d\log_2 k/(4L)\rfloor}\), the least prime
\(p\equiv1\bmod M\) satisfies \(M<p\ll M^L\) \cite{linnik}, and
\(2n\mid M\) for large \(j\). Two distinct vectors in
\(\{0,\ldots,\lceil p^{1/d}\rceil\}^d\) have the same child evaluation,
so \(\eta\le d\lceil p^{1/d}\rceil^2=O(d\sqrt{k})<2k-1\).
The shell algorithm therefore takes polynomial time on these supplied
inputs, given \(p\) and \(r\). A decoder that materializes every attainable
syndrome at a packet cut stores \(p=2^{\Theta((\log n)^2)}\) entries.
Here even \(\eta<k\) eventually, so the earlier
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/PAIRED_SWITCH_PLACEMENT.md#successive-child-ideals-through-a-fixed-search-radius}{support test on child ideals}
also recovers the shell. The signed-unit bound adds the interval
\(k\le\eta<2k-1\).

When \(k=4\) and \(\eta\ge7\), one can test mixed packets through any
cap \(B\le\eta\) without scanning \(p\) residues. At least one of the
pairs \((z_0,z_1),(z_2,z_3)\) costs at most \(\lfloor B/2\rfloor\).
Multiplication by \(X^2\) moves the second pair into the first position,
with a common signed rotation. In rank \(2d\) enumerate the first pairs
\((u,v)\) through this cap with \(v(\alpha)=r^{-1}u(\alpha)\).
For each orbit of \(t=u(\alpha)\ne0\) under multiplication by \(\alpha\),
retain a cheapest pair and its actual \(t\). Two rank-\(d\) closest-vector
queries price the other packets at \(r^{-2}t,r^{-3}t\). Every choice in
those cosets completes the pair and the four costs add. If the least sum
on every such orbit exceeds \(\eta\), taking \(B=\eta\) certifies the
entire shell, including possible ties at the endpoint.

\paragraph{Finite computations.}

For \(k=4,d=16\), the test at \(p=65{,}537\) gives \(\eta=5<7\).
Here the child evaluation coordinates are the powers of two up to a
signed permutation. A relation of cost five represents twice one power
by another; no sum of distinct signed powers in this range vanishes
modulo \(65{,}537\). At the least prime above \(2^{40}\) congruent to
one modulo 128, \(p=1{,}099{,}511{,}628{,}161\), the child minimum is
52. The rank-32 search through 26 found 227,328 nonzero pairs. Its
7,104 residue orbits required 7,104 third-packet queries and 416
fourth-packet queries. None completes a mixed word through 52.
In both examples the 32 shortest child words lift to exactly 128
shortest original vectors.

\begin{center}
\begin{tabular}{lrr}
\toprule
Rank-64 method & \(p=65{,}537\) & \(p=1{,}099{,}511{,}628{,}161\)\\
\midrule
Packet shell, supplied cap & 0.178 s & 5.916 s\\
Packet shell, cap from child & 0.263 s & 5.341 s\\
Full-rank enumeration, complete shell & 0.340 s & timeout\\
\texttt{fplll}, one shortest vector & 0.316 s & timeout\\
\bottomrule
\end{tabular}
\end{center}
The first and third rows received the same closed cap and used the
same C++17 integer enumeration code. The second row first solved
rank-16 SVP to obtain its own cap. The full-rank search used sign
symmetry and an LLL-reduced basis. The last row is an independent
\href{https://github.com/fplll/fplll/blob/5.5.0/fplll/main.cpp#L255-L258}{proved-mode SVP search}.
Times are medians of three serial runs on an Apple M5 from process
launch through original-coordinate verification. The separate
cap-discovery series ranged from 4.57 to 10.87 seconds on the larger
prime. One-time compilation is excluded. A timeout ended that method's
trials after 15 seconds of search. With additional BKZ-20 preprocessing
(up to four tours), both full-rank methods again reached the cutoff on
the larger prime.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/punctured-compare.json}{Inputs, preprocessing, node counts and individual runs.}

For a direct test of Theorem~\ref{thm:profile}, take \(n=8\), \(d=2\), \(i=\zeta^4\), and \(P=(17,\zeta-3)\). From a changed integer basis the program extracted the two-dimensional projection, computed the cut widths, and decoded a shortest vector and a closest point. The CVP target for both ideals was \((9,-13,18,4,-17,11,7,-3)/11\). Independent enumeration in the original eight-dimensional metric agreed with the following squared lengths.
\[
\begin{array}{lrrrr}
\toprule
 I & r & W_d & \text{minimum (multiplicity)} & \text{target distance}\\
\midrule
 \pi(2+i)P & 1 & 17 &20\ (80)&838/121\\
 \pi^{-5}(2+i)^{-1}P^{-1}&3&17&1/17\ (16)&302/10285\\
\bottomrule
\end{array}
\]
Both closest points were unique. Every interior cut had width 17. The small-block implementation uses certified finite enumeration for the local searches. The uniform dimension bound in the theorem uses \cite{mv}.

A separate test measured the widths without decoding. At \(n=32,d=4\) we used exponent \(-11\) at two, the extended factor \((2+\zeta^{8})^{37}\), and three further prime exponents \(+1,+1,-1\) above \(17,193,257\), respectively. The first of these lies over the same rational prime as the extended factor. The basis gave \(r=5\) and successive interior widths
\[
     843217,\ 49601,\ 843217,\ 49601,\ 843217,\ 49601,\ 843217 .
\]
The local congruences give the same pattern. The checks at 193 and 257 cross every interior cut, while the check at 17 crosses every other one. The factor with exponent 37 makes no contribution to these widths.

Two larger examples illustrate what the complexity bound measures. In degree 64 the all-odd product \((17,\zeta^8-3)(257,\zeta-9)\) had a unique closest point at squared distance \(9949/961\) with 4,369 states at the peak. An independent search enumerated candidates inside the eight smaller blocks and joined them at 257. It found the same answer and was faster on this target. In degree 1024 a prime of index \(97^{64}\) gave squared distance \(124484/961\) with 16 ties. Exact enumeration in the 64 local blocks agreed. The latter example already admits single-prime descent. It illustrates the distinction between the absolute norm and the local state count.

At rank 1024 a second comparison used primes congruent to \(63\bmod128\).
After descent to degree 64, a fixed involution reduces a possible
improvement to two rank-32 words with matching parity. One method
enumerates the entire partner ball. The other searches only parity
classes requested by actual light words, using their costs to tighten
the partner radius. At the first 160-bit prime in this progression the
two C++ searches visited 502,146,464 and 13,617,107 partner nodes
respectively. Enumeration took 44.05 and 1.00 seconds. Including
basis preparation and verification at all 32 original places, the runs
took 46.90 and 3.47 seconds and certified squared minimum 4,095.
The corresponding 128-bit runs certified 1,068 in 60.61 and 8.27 seconds
overall. These totals exclude prime selection and compilation.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/prime-parity-controls.json}{Matched inputs, node counts and timing boundaries.}

At smaller prime height, direct enumeration of sparse coefficient
vectors won on all four 16-bit rank-2048 controls. At \(p=36{,}607\)
it took 0.069 seconds against 2.778 seconds for selective parity
search, with squared minimum six verified at all 128 conjugate places.
These times cover search alone. At such small squared lengths the
direct support search has few coefficients to assign.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/prime-low-controls.json}{Four low-height controls.}

At the 42-bit prime 2,199,023,265,793, imposing 15, 31 and 63
evaluations gives full coefficient ideals at ranks 256, 512 and 1,024.
All three squared minima are 55, with 512, 1,024 and 2,048 signed
shortest vectors. The evaluations constrain every packet residue to a
common scalar multiple of one known vector. Pricing a nonzero scalar
excludes mixed packets through 55. The zero scalar reduces to an
exact rank-16 search.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/multi-evaluation/README.md}{Defining equations, full HNFs and shell replay.}

\paragraph{Official Darmstadt ideals.}\phantomsection\label{bench:darmstadt}
On the rank-256, conductor-512, seed-zero input, the shortest vector listed
on 16 December 2026 was Niharika Gauraha's, of squared length 601,161,490.
Our vector has squared length 299,135,891, a reduction of 50.24\%
in squared length and 29.46\% in length. A search from the organizer
basis took 739.31 CPU seconds through its 192-row reduction and stock
sieve readout. Correcting pairs from its terminal database took a further
30.94 GPU seconds. Re-emitting that database for the experiment cost
60.52 native CPU seconds. On seed one the final sieve returned 284,528,569
between 45.47 and 63.20 native CPU seconds. The required stages took
749.17 CPU seconds, or 968.69 including three earlier diagnostic runs. Global optimality remains open.

A shorter schedule starting from the two organizer bases first beat
601,161,490 in 160.01 and 147.92 CPU seconds (586.86 and 497.42 seconds
elapsed on the shared Apple M5). The matched ordinary runs remained
above it, even with five intermediate diagnostic sieves, after 243.62 and
236.64 CPU seconds. With those same diagnostics the new runs cost 171.53
and 175.04 CPU seconds. Gauraha's
listing gives no comparable time. In a separate three-seed comparison,
both reductions began with the same full basis, used a 120-CPU-second
allowance and ended with the same stock sieve on 112 rows.
\begin{center}
\begin{tabular}{r rr rr}
\toprule
& \multicolumn{2}{c}{Whole-basis BKZ} & \multicolumn{2}{c}{Projected panels}\\
Seed & Squared length & CPU s & Squared length & CPU s\\
\midrule
0 & 850,491,994 & 425.94 & 375,234,485 & 416.93\\
1 & 943,881,438 & 419.08 & 402,325,414 & 408.21\\
2 & 899,518,258 & 415.26 & 446,036,082 & 421.63\\
\bottomrule
\end{tabular}
\end{center}
These totals include basis preparation and signed readout. The first
112 rows of each final basis also explain a geometric advantage. For each
input a fixed packing bound scales as \(\det(BB^{\mathsf T})^{1/112}\)
for the supplied 112-row matrix \(B\). On the three panel heads the
guaranteed squared lengths fall to 582,769,799, 583,431,192 and
570,265,077. All three whole-basis control heads gave ceilings above
one billion. This retrospective determinant test uses no emitted vector.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-head-volume/README.md}{Six exact Gram determinants and bounds.}
The reduction
in squared length repeated on the designated third seed, whose whole-basis
control was added after the panel run. On two rank-1,024 inputs the
same comparison on prepared 224-row sections reduced squared length by
12.55\% and 7.49\% at 36 reduction and 12 sieve CPU seconds per arm.
In a longer comparison from the same checkpoints, conditioning and readout
cost 177.68 and 178.23 CPU seconds. These runs gave 41.62\% and 28.44\%
smaller squared lengths than unchanged stock given 180.95 and 180.58
kernel CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/projected-224/README.md}{Rank-1,024 signed comparisons and setup costs.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-cold/README.md}{Signed comparisons and reproducible checks.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/speed-threshold/README.md}{Time to the first verified crossing.}

On the distinct rank-256, conductor-257 input, the coefficient norm varies
with the choice of cyclic origin. The centered search returned 340,041,388
as emitted and 338,906,332 at its best origin, in 581.46 CPU seconds from
the organizer basis. Christopher Smith's listed word scores 553,118,577
as submitted and 552,357,480 at its best origin. The origin-matched
decrease is 38.64\% in squared length. Smith reported eight seconds.
At rank 60, conductor 61, our 23.65-CPU-second search from the organizer
basis proved the exact squared minimum 4,363,319. A rotation of Smith's
listed 4,434,614 attains that minimum.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/standings/README.md}{Dated standings and original-coordinate comparison.}

At rank four, the SVP Hall of Fame cutoff is unattainable for every
conductor-eight ideal \(I\) of determinant \(P\) in the coefficient basis.
For nonzero \(w\in I\), the four signed rotations \(w,Xw,X^2w,X^3w\)
are linearly independent because multiplication by \(w\) is invertible in
\(\mathbb Q[X]/(X^4+1)\). They span a sublattice of \(I\), so its determinant
is at least \(P\). Each rotation has length \(\lVert w\rVert_2\), giving
\(P\leq\lVert w\rVert_2^4\) by Hadamard's inequality. The organizer's
SVP rule requires length below
\((1.05\,2^{1/4}/\sqrt{\pi})P^{1/4}<P^{1/4}\).
\href{https://www.latticechallenge.org/ideallattice-challenge/index.php}{Organizer's length cutoffs.}

For seed zero and cyclotomic index twice the rank, each complete-shell
count includes both signs. Wall times are in seconds on an Apple M5.
The two counters used the same squared cap. The one-vector
\texttt{fplll} 5.5.0 call proves optimality without a supplied cap.
\begin{center}
\begin{tabular}{r r r r r r}
Rank & Squared minimum & Signed count & \texttt{fplll} one & \texttt{fplll} all & Our search, all \\
\hline
16 & 1,711,513 & 32 & 0.323 & 0.337 & 0.276 \\
32 & 2,854,632 & 64 & 0.399 & 0.428 & 0.330 \\
64 & 4,906,283 & 128 & timeout 240 & timeout 600 & 179.16
\end{tabular}
\end{center}
At ranks 16 and 32 the entries are three-run medians from the official
bases. At rank 64 all searches started with the public candidate and a
verified reduced basis. The Euclidean \texttt{fplll} counter spent a
further 2.31 seconds selecting a basis before its single timed search.
A separate 60-second \texttt{fplll} run logged three antipodal pairs, the first
0.875 seconds after launching the counter. Rotating one member gives 128
candidates.
The orbit average of our second triangular form is bounded by the
original Gram, so at least one representative of every orbit through
the cap survives. Fitting the form, exhausting the traversal, checking
the original norms and expanding signed rotations certified all 128
shortest vectors in the public orbit. A companion \texttt{fplll} search
using the same orbit inequality reached a 300-second limit, including
3.05 seconds to fit the form and select and reduce its ellipsoid.
On this basis our completed search used 123.38 CPU seconds.
In a separate run on the same basis, enumeration through squared norm 4,927,443
certified two shells of 128 signed words each in 92.79 CPU seconds.
The first shell generates a proper ideal. A basis of 49 first-shell
and 15 second-shell words has the organizer determinant, so 4,927,443
is the least possible maximum squared row norm of a full basis.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank64-basis/README.md}{Basis and two-shell counts.}
On the independent rank-64 seed-two input the squared minimum is 4,832,793.
A complete search recovered its 128 signed rotations from the organizer HNF.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank64-seed2/README.md}{Seed-two shell and complete replay.}
Both original counters also agreed on all shortest vectors at ranks 16 and 32
for seeds 1, 2 and 3. On \(D_8\), rotating one proved shortest vector
gives 16 of the 112. The complete searches recovered all seven signed
orbits in 0.310 seconds with \texttt{fplll} and 0.245 seconds with
the integer traversal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md}{Inputs, run records and reproduction instructions.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/shortest-vectors.json.gz}{Complete signed vector lists.}

At rank 128, conductor 256, seed zero, Xixuan Deng's public vector has
squared norm \(14{,}303{,}762\). Enumeration in the rank-128 ideal
generated by its rotations gave exactly 256 signed shortest vectors.
Adjoining two independent integral half-sums of rotations enlarges
this ideal fourfold. The determinant check removes the entire factor of
four from its index, and the same 256 vectors form the complete shortest
shell of the larger ideal. In the full ideal, the smallest odd
prime-ideal norm is 257. Below \(257^2\), there are 49 possible odd
prime-ideal norms. For each, the degree-32 class test described below
excludes all orientations. The dyadic prime is principal. Thus the
cofactor norm is at least 66,049, and the arithmetic--geometric mean
inequality gives a squared minimum of at least 1,237,532.
Two full-ideal traversals each received 20 minutes at Deng's squared norm.
On a BKZ-reduced input basis the traversal visited 212,156,416 nodes and
reached only zero. A second basis retaining 41 of the public rotations
produced 98 verified signed rotations in 229,142,528 nodes. Both trees
were unfinished. The 2013 SVP submission by Ishiguro, Kiyomoto,
Miyake and Takagi gives a word \(x\) of squared length 8,757,825 on
the same input. Earlier complete searches through 2,200,000 and 2,000,000
on seeds zero and one visited 1,029,888,980 and 2,383,035,516 nodes.
Both found only zero. The verified intervals for the two full ideals are
now \([2{,}304{,}501,8{,}757{,}825]\) and
\([2{,}129{,}501,13{,}293{,}838]\). On seed one the 17 December
Approx-SVP standings list the earlier word of squared length 13,336,302.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank128.md}{Current intervals and scope of the earlier public replays.}
A 30-minute traversal on seed zero at
the public upper endpoint returned 112 signed words before rotation
and recovered its 256-word orbit. The full traversal remained unfinished.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank128.md}{Rank-128 input and whole-ideal bounds.}

Dividing \(xR\) by two distinct prime factors above 257 and one each
above 149,249 and 8,784,641 gives a subideal \(J\) of the challenge
ideal \(I\). Its complete first shell consists of the 256 signed
rotations of \(x\). The indices are \([J:xR]=86{,}596{,}770{,}229{,}539{,}841\)
and \([I:J]=47{,}912{,}896{,}366{,}045{,}769{,}656{,}633{,}601\).
Averaging a quadratic form over rotations places a representative
of every through-cap orbit in one of 170 terminal triples of basis
coordinates. Earlier searches and bounds covered 154. The remaining
16 split into 316 disjoint cases and took 2,415.63 kernel CPU seconds.
Their 79 leaves priced to zero or a rotation of \(x\), up to sign.
The same shell follows by inclusion for all 1,040 intermediate lattices
between \(xR\) and \(J\), including 16 ring ideals.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/four-factor-shell/README.md}{Congruences, orbit bound and portable reader.}

At rank 256 let \(I\) denote the challenge ideal of index \(P\). For a
nonzero \(x\in I\), the integral ideal \(A=(x)I^{-1}\) satisfies
\(q(x)^{128}\ge P N(A)\) by the arithmetic--geometric mean inequality.
Up to norm \(35{,}000{,}000\) a cofactor has at most one odd prime
factor, since the smallest odd prime-ideal norm is \(7{,}681\).
The dyadic prime is principal, whereas the class of \(I\) has nontrivial
image under the relative norm to the degree-32 subfield. Class tests
in degrees 16 and 32 leave
four places for the odd factor, all of norm \(17{,}049{,}089\).
Taking the relative norm of its product with \(I\) to the degree-64 field
\(\mathbb Q(z-z^{-1})\), where \(z=\zeta_{512}^2\), gives just two
ideals \(J\). If \(J=(g)\), the fractional
ideal \(J/\bar J\) contains \(g/\bar g\), whose squared conjugate
magnitudes average to one. Exact enumeration of both closed unit balls
found only zero. In the final window above \(25{,}000{,}000\), two of
2,256 candidate norms passed the first class test. For each, the eight
allowed orientations in degree 32 and the sixteen in degree 16 were
disjoint. Thus \(N(A)\ge35{,}000{,}001\) and \(q(x)\ge1{,}200{,}456\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/class-window.md}{Cofactor inventories and exact replay.}

An initial upper bound uses a spherical code.
Put \(s=1192617/3125000\), and write \(P_j\) for the degree-\(j\)
zonal spherical polynomials on \(S^{255}\), normalized by \(P_j(1)=1\).
Write \(d_j\) for the dimension of the degree-\(j\) spherical harmonics.
Choose \(g=\sum_{j=0}^{15} g_jP_j\) by requiring the first 16
coefficients of \(h=(t-s)g\) to be \(d_0,\ldots,d_{15}\).
The three-term recurrence gives a rational tridiagonal system.
Its solution has \(g_j>0\) and the remaining coefficient \(h_{16}>0\).
The addition theorem and the product of positive semidefinite kernels
give nonnegative spherical coefficients for \(f=gh=(t-s)g^2\).
Its constant coefficient is \(f_0=\sum g_jh_j/d_j=\sum g_j\).
On a code with pairwise inner products at most \(s\), the off-diagonal
values of \(f\) are nonpositive. Positivity of the spherical kernels bounds the sum
over all ordered pairs below by the constant coefficient times the
square of the code size. Hence the code has at most
\(A=\lfloor f(1)/f_0\rfloor=14520436246816290359246515\) points.

Let \(\mu\) be the squared lattice minimum and
\(r^2=\mu/[2(1-s)]\). Some translate of the radius-\(r\) ball
contains at least \(\pi^{128}r^{256}/(128!P)\) lattice points,
by averaging. Choose its center off the lattice. Radial projection
of the points gives a code of the preceding type: two radii
\(a,b\le r\) and an angle of cosine greater than \(s\) give squared
distance less than \(a^2+b^2-2ab\,s\le2(1-s)r^2\). The last inequality
follows by checking the corners of \([0,r]^2\), since \(s\le1/2\).
Thus \(\mu\le 2(1-s)(128!AP)^{1/128}/\pi<31{,}360{,}004\).
The resulting integer bound \(31{,}360{,}003\) was the cap used in the
enumeration experiments below. A search over the integral real profile \(x\bar x\) exhausted the cap
1,440,000 and gave the whole-ideal lower bound 1,440,001.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/profiles/README.md}{Real-profile tests at ranks 128 and 256.}
\href{https://arxiv.org/abs/1212.5966}{Cohn and Zhao, Proposition 2.1 and Corollary 3.2.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/packing_bound.py}{Rational polynomial and endpoint verification.}

For a stored basis with squared Gram--Schmidt lengths \(d'_j\), let
\(\theta(u)=\sum_{m\in\mathbb Z}\exp(-um^2)\). The number of feasible
suffixes beginning at \(i\) in a Fincke--Pohst search through \(B\)
is at most \(\exp(tB)\prod_{j=i}^{256}\theta(td'_j)\) for any \(t>0\).
Each suffix contributes at least \(\exp(-tB)\) in Gaussian weight;
Poisson summation bounds each shifted Gaussian sum by the centered one.
Summing these bounds over depths and adding the root includes prefixes
with no feasible child. At \(B=31{,}360{,}003\) this gives fewer than
\(2^{490}\) nodes on the block-40 basis derived from the official Hermite
normal form, and fewer than \(2^{561}\) on the block-24 basis derived
from Huiwen Jia's word. At the earlier cap of \(33{,}499{,}932\) the respective bounds were
\(2^{497}\) and \(2^{567}\). In 20 minutes on the first basis our
integer search visited 90,894,336 nodes and reached only zero.
Two PARI enumerations on that basis also reached the time limit.
The published comparison records the Gram precision, CPU times
and one-vector trials on the shared machine.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#rank-256-enumeration-bounds}{Bases, time limits and observed returns.}

Rotation reduces the cost bound on the same full ideal. Let
\(v_j\) be the orthonormal Gram--Schmidt directions of the block-40
basis. In the unitary Fourier basis of the negacyclic shift, write
\(\widehat v_j(k)=256^{-1/2}\sum_{\ell=0}^{255}v_{j,\ell}
\zeta_{512}^{k\ell}\), for odd \(k\) modulo 512. We choose positive
rational weights \(w_j\) and verify
\(\sum_j w_j|\widehat v_j(k)|^2\le1\) at every frequency using
outward bounds. Averaging \(\sum_j w_j\langle z,v_j\rangle^2\) over the
256 shifts of \(z\) cancels every cross-frequency term and leaves at
most \(q(z)\). Some shift of each word through \(B\) therefore passes
the weighted test. Using \(w_jd'_j\) in the theta product above gives
fewer than \(2^{448}\) nodes in the exact weighted Gram--Schmidt tree,
down from \(2^{490}\). A simpler test bounds the squared projection of
some shift onto the last 148 directions by 20,254,542. The integer
walkers round their descriptors outward, reprice leaves in the original
norm and restore rotations. In one hour the suffix and weighted searches
visited 1.66 and 1.25 billion nodes, respectively. Each reached its
time limit without returning a nonzero word through the cap.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#rotation-tests-on-the-full-ideal}{Fourier certificates, search controls and timed traversals.}

There is also a lower bound on the work that this choice of basis
imposes. At a suffix of dimension \(d\), rescale its orthogonal
Gram--Schmidt directions by \(\sqrt{\max(1,w_j)}\).
Every projected point of squared norm at most \(B\) after this
rescaling passes both tests. Write \(D\) for the covolume of the
rescaled projected lattice. For its Gaussian sum
\(Z(a)=\sum_v\exp(-a\|v\|^2)\), Poisson summation gives
\(Z(a)\ge(\pi/a)^{d/2}/D\) and
\(-Z'(a)/Z(a)\le d/(2a)\) by differentiation of the dual sum.
Summing \((1-\|v\|^2/B)\exp(-a\|v\|^2)\) at \(a=(d+2)/(2B)\)
therefore gives at least \((2\pi B/(d+2))^{d/2}/((d+2)D)\)
sign classes through the cap. The unscaled projected covolume
is \(P\) divided by the covolume of the initial basis rows.
At depth 112 on the same block-40 basis, the measured determinant
and fitted weights give more than \(2^{337}\) surviving sign classes.
This counts partial assignments, including ones with no short completion.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/enumeration_floor.py}{Exact determinant and state-count verification.}

On the full rank-1,024 seed-zero input, an ordinary search through the
existence cap 115,478,643 admits at least \(2^{8235}\) assignments at depth
576 alone. The weighted search covering the entire ball admits fewer
than \(2^{8131}\) across all depths. On seed one the corresponding counts
at cap 115,469,799 are at least \(2^{8321}\) at depth 560 and fewer
than \(2^{8212}\) overall. These bounds count nodes on the same bases.

For \(1\le k\le n/2\) and a shortest word \(x\), every nonzero \((1\pm X^k)x\) has squared norm
at least \(q(x)\). Adding nonnegative multiples of
\(q((1\pm X^k)x)-q(x)\) to the rotation-averaged energy therefore gives an
upper bound on that energy at \(x\). Bounding it Fourier mode by mode
tightens the two tree sizes to fewer than \(2^{8127}\) and \(2^{8207}\)
nodes. The same argument retains every orbit locally minimal under the
positive-weight multipliers. Every nonlocal word descends to one of
these orbits by strictly decreasing positive integral grade. Reversing
the steps by exact division in the ideal recovers the entire ball.
With 15 and 19 multipliers, the disjoint balls of radius
\(\sqrt{\mu_{\rm lower}}/2\) around the output words bound the extra
division trials by \(2^{4542}\) and \(2^{4543}\), respectively.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/tree-cost/README.md}{Input geometry, annulus inequalities and independent prices.}

For Niharika Gauraha's December 15 rank-256 words \(x,y\) of squared
lengths \(601{,}161{,}490\) and \(655{,}135{,}883\), the first shells
of \(xR,yR\) consist of the 512 signed rotations of each generator.
From each generator and organizer basis, our serial enumeration and
verification took 1.09 and 1.20 CPU seconds (3.26 and 2.35 wall).
PARI returned the same sets in 4.94 and 10.91 CPU seconds (15.52 and
30.56 wall). Compiling both of our executables took 1.84 CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/principal-timing.json}{Matched timing records.}
In \(R=\mathbb Z[\zeta_{512}]\) the resultant indices
\(|N(x)|/P,|N(y)|/P\) have 1,082 and 1,086 bits and are coprime.
Their sum ideal therefore equals \(I\). Every nonzero word through the
packing cap needs both generators. The eightfold dyadic saturation
of \(xR\) retains the complete first shell.
\href{https://www.latticechallenge.org/ideallattice-challenge/alphasvphalloffame.php}{Darmstadt submissions.}

A split-prime enlargement of \(xR\) and its eightfold dyadic extension
also retain that shell. The latter contains \(188{,}203{,}212{,}300{,}296\)
cosets of \(xR\). Of 120 nonzero residue orbits in a 48-coordinate
projection, integral filters excluded 116 and affine searches the other four.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-enlargement/README.md}{Scalar residues and complete shell replay.}

The first 134 rows of a basis built with four known words guaranteed a
squared length at most \(542{,}253{,}163\), below the incoming \(546{,}724{,}354\).
Pumping took 190.04 CPU seconds (649.26 seconds wall). On the first
112 reduced rows, stock BGJ1 beat the listing in 16.29 CPU seconds
and reached \(467{,}271{,}775\) in 66.58. Its terminal database gave
\(571{,}210{,}900\). The old and new 112-row spans meet in dimension 90.
Each excludes every rotation of the other's winner. A one-row exchange
took 1.74 CPU seconds to select. The ensuing sieve beat the listing in
6.66 CPU seconds and ultimately reached \(531{,}445{,}611\).
At rank 512 both 146-row pump-and-sieve runs missed their incoming records.
On later 160-row bases signed packing guarantees squared lengths at most
378,596,398,191 and 431,378,032,295. In the original orders the first
prefixes to certify improvement have 147 and 145 rows. On 149 and 148
rows fplll reached 12 solver CPU seconds per seed without a complete leaf.

On the 160-row bases we tested 64 fixed tails per seed, allowing all
integer corrections on the first 48 rows. Reducing the dual basis and
reversing the primal order cut visits from 5,968,688 to 138,875 and
26,401,890 to 179,163. Both orders certified every tail empty through
the incoming record. Elapsed times fell from 1.605 to 1.513 and 2.274
to 1.427 seconds, including setup and verification on the supplied
bases and tails. On the same panels stock fplll proved CVP finished
18 and 20 of 64 targets in 35 CPU seconds per seed (44.04 and 40.47
seconds wall). Each completed call also gave the exact distance above
the cutoff.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/attained-words-dec16/README.md}{Signed vectors, prefix determinants and search timings.}

Write \(z,w\) for the rank-256 words of squared lengths
\(467{,}271{,}775\) and \(531{,}445{,}611\). In each proper principal
ideal the first two shells each consist of 512 signed rotations.
The seconds have squared lengths \(767{,}981{,}458\) and \(810{,}032{,}458\),
represented by \((1+X^{29})z\) and \((1+X^3)w\). Both binomials have
even coefficient sum and norm two. Thus the 256 rotations of each second
word form a shortest integral basis of the even-multiplier subideal.
Both shells of \(zR\) persist in its \(22{,}916{,}609\)-fold enlargement.
Averaged 48-coordinate bounds put every added coset at squared length
at least \(779{,}078{,}696\). The remaining index in \(I\) has 1,004 bits.
From the supplied generators, Hooiwagen certified both shells in 1.52
and 3.33 CPU seconds. Stock fplll recovered the same 1,024 signed words
per input in 5.46 and 5.75 CPU seconds.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-record-shell/README.md}{Signed shell certificates, timings and enlargement.}

In either ordering \((u,v)\) of \(z,w\), the additive order of \(v\)
modulo \(uR\) is \([I:uR]\), so \(I=uR+\mathbb Z v\).
Through the full-ideal packing bound \(31{,}197{,}725\), every coset
\(kv+uR\) with \(0<|k|\le 2^{64}\) is empty in the ball. Including
rotations gives \(2^{73}\) distinct nonzero classes in each quotient.
The search appends the bounded scalar \(k\) to a projection of the
physical coordinates and checks one integral ellipsoid for the whole
interval. On the same \(2^{24}\) positive labels in the \(zR,wR\)
quotients, this took 0.66 and 0.68 CPU seconds, versus 3.23 and
2.41 for screening individual labels, including input checks and setup.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank256-record-shell/README.md}{Interval proof, rotation counts and matched timings.}

For the public words \(x,y\), let \(J\) be generated by the first
128 rotations of each, in alternating order. Its index \(M=[I:J]\)
has 1,013 bits. Projecting away the first 208 rows excluded 9,562
specified nonzero cosets at squared radius \(33{,}499{,}932\).
On the same 18,504,221 nodes, the full and projected kernels took
414.40 and 71.88 seconds. At \(31{,}360{,}003\) the projected search
excluded 164,608 labels and their distinct negatives in 245,682,729
nodes and 941.40 seconds of kernel wall time.

At the smaller cap many other labels pass this projection.
Nearest-plane reduction places their representatives in an orthogonal
box with squared diagonal at most \(4{,}206{,}689{,}574\). Divide each side
into twelve intervals and subtract one member of the most populated cell.
This gives at least \(\lceil M/12^{48}\rceil>2^{840}\) distinct labels
of projected squared length at most \(4{,}206{,}689{,}574/144\).
To check distinctness after projection, take the row matrix \(A_J\). An
integral solution of \(A_Jw=h e_{256}\), \(h=|\det A_J|\), satisfies
\(\gcd(h,w_1,\ldots,w_{256})=1\). Pairing with \(w\) modulo \(h\)
has kernel \(J\) and vanishes on the discarded real directions.
The label of \(\zeta_{512}^{128}x\) has order \(M\), so this word and
the rows of \(J\) generate \(I\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/affine_suffix.py}{Coset labels, interval bounds and replay.}

For the principal ideal \(yR\), the order of \(x\) modulo \(yR\)
equals \([I:yR]\), so one integer \(k\) addresses all cosets. A word
in \(kx+yR\) has prescribed fractional coordinates in the rotation
basis of \(y\). For six coordinates, the verifier bounds the sum
of their squares on the original ball by the largest eigenvalue of
their dual Gram matrix times the cap. It then exhibits an arithmetic
progression of more than \(2^{174}\) distinct labels on which the
sum of squared distances to the nearest integers exceeds that bound.
This rejects the whole progression with six coordinate inequalities.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/principal_progressions.py}{Exact progression, coefficient bounds and original indices.}

The order of a coset supplies a cheaper test for many other labels.
For an integral ideal \(A\subset I\), the elements of \(I/A\) killed
by \(t\) have an ideal as their inverse image \(J_t\). If \(z\ne0\)
lies in this ideal, then \((z)\subset J_t\) and
\(q(z)^{128}\ge |N(z)|\ge [R:J_t]\). For \(A=yR\) the quotient
is cyclic. A word through 31,360,003 therefore has order greater
than \(2^{457}\) modulo \(yR\). For \(xR\) the odd part is cyclic
and the 2-part is \((\mathbb Z/2)^3\), giving order greater than
\(2^{452}\). For the order-\(23{,}525{,}401{,}537{,}537\) enlargement of \(xR\),
the class test alone gave a squared floor of \(328{,}385{,}308\).
The complete coset enumeration above gives its exact minimum \(601{,}161{,}490\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/rank_scaling_transfer.py}{Class calculation.}

A second classical comparison counts exact rank-256 closest-vector calls.
Odd index identifies \(I/2I\) with binary coefficient strings. A Voronoi
facet vector and its negative are the unique shortest pair in their
parity class. A string of period less than 256 is fixed by the quarter
turn, which cannot preserve such a pair. The remaining strings give
\((2^{256}-2^{128})/256\) rotation orbits. One closest-vector call
per orbit, followed by signed rotation of its answer, supplies all
facet directions. These suffice to traverse the closed ball from zero:
every nonzero lattice point has a strictly shorter facet neighbor.
The call count excludes storage and traversal. For a single shortest
word, one call on the affine slice with odd first coefficient suffices,
since every shortest word has an odd coefficient that can be rotated
there.
\href{https://cseweb.ucsd.edu/~pvoulgar/files/voronoi_full.pdf#page=6}{Voronoi's criterion, Theorem~2.3.}

Every nonzero word \(x\) through this upper bound generates
\(K=\mathbb Q(\zeta_{512})\), and \(x\bar x\) generates its real subfield.
Indeed, the ideal is the kernel of evaluation modulo
\(P\ge 2^{2559}\). Evaluation remains onto on the integers of any
subfield \(F\), since integer constants represent every residue.
For a nonzero element of that kernel, \(P\) therefore divides its
absolute field norm from \(F\). If \(x\) lies in a proper subfield of
degree \(d\le128\), the arithmetic--geometric mean inequality on its
squared conjugates gives \(q(x)\ge P^{2/d}\). If \(x\bar x\) lies in
a proper subfield of the real field, its degree is at most 64 and its
conjugates are positive, so their average \(q(x)\) is at least
\(P^{1/64}\). Both lower bounds exceed \(10^{12}\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/README.md#darmstadt-challenge-ideals}{Original inputs, certificates and replay instructions.}

Averaging the spherical polynomial over translates of a ball gives
a sharper packing bound. For each pair of sufficiently separated
points, integration over the intersection of their two balls gives
a nonpositive contribution. The diagonal term and the positive
constant coefficient then bound the mean point count. At the next
integer squared radius the excess over this bound must come from
shorter differences. Bounding the contribution per difference, or
counting signed sums of rotations when the minimum is small, gives
the following counts in the original ideals. For the existence bound, weight a point at radius \(r\) in the unit
ball by \(W(r)=\exp(\lambda(1-\sqrt{r^n}))\), with \(\lambda=4/3\) at rank 256 and \(\lambda=2\) at ranks 512 and 1,024.
Under uniform volume, \(r^n\) is uniform on \([0,1]\).
The diagonal penalty is \(M(2\lambda)/M(\lambda)^2\), where
\(M(t)=2(e^t-1-t)/t^2\). A certified weighted angular integral permits
the larger endpoint used for the existence column. The counting column
uses the earlier unweighted calculation.
\begin{center}
\begin{tabular}{rr rrr}
\toprule
Rank & Seed & Existence cap & Counting radius & Orbits, at least\\
\midrule
256 & 0 & 31,197,725 & 31,238,506 & 129\\
512 & 0 & 59,525,669 & 59,577,660 & 87,382\\
512 & 1 & 59,484,683 & 59,536,639 & 176,412\\
1,024 & 0 & 115,466,117 & 115,516,807 & 18,280,805,147\\
1,024 & 1 & 115,457,274 & 115,507,961 & 18,280,805,147\\
\bottomrule
\end{tabular}
\end{center}
Both radii are squared. Every counted orbit lies within the counting
radius and contains \(2n\) distinct nonzero words. These proofs
give existence and population bounds without constructing coordinates.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/cumulative-packing/README.md}{Orbit counts and arithmetic replay.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/whole-four/README.md}{Radial integral and verification of the four higher-rank bounds.}

If the squared minimum in either dyadic ideal is at most \(U\), the
\(n\) independent rotations of a first have squared lengths at most \(U\).
Saturate the span of each successive prefix inside the full ideal.
At each step the new quotient is infinite cyclic. If the incoming
vector generates it, keep that vector. Otherwise a primitive lift has
perpendicular squared length at most \(U/4\). Rounding its earlier
coordinates costs at most \((i-1)U/4\) at step \(i\), since each
preceding squared Gram--Schmidt length is at most \(U\). Thus some
integral basis has maximum squared row length at most \(nU/4\).
On all four higher-rank inputs this is below the Approx-SVP cutoff.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/short-bases/README.md}{Basis argument, antecedents and four numerical bounds.}

For the seed-zero inputs of ranks 512 and 1,024, lower bounds come
from the degree-32 field used above. The relative norm of each input ideal is its
contracted evaluation ideal: it is contained in the contraction
and both have absolute norm \(P\). The tables for the rank-256 calculation also give the class of each
higher-rank prime after multiplying by its relative residue degree.
Of the 2,164 possible odd prime-ideal norms through 17,049,089 at
rank 512, two survive the degree-32 test. Neither admits an orientation
passing the degree-16 test. At rank 1,024 all 1,061 candidates fail in
degree 32. The dyadic prime is principal and the smallest odd norm,
12,289, has square above the cutoff. Thus
\(q(z)^{n/2}\ge17{,}049{,}090P\), giving squared lower bounds
1,118,619 and 1,082,344.

Relative norms give a further test. In a real subfield of degree $m$,
write $H$ for the relative norm of $x\bar x$ and $g=n/(2m)$.
Its positive conjugates obey $\sum H_j^{1/g}\le m q(x)$ by
arithmetic--geometric mean on the fibers. Their product is at least
$17{,}049{,}090P$. At fixed $q(x)\le B$ these two constraints put $H$
in a ball about the constant $B^g$. Complete searches of the
degree-64 real evaluation ideals give whole-input squared floors
1,120,604 and 1,082,809 from this published cofactor alone.
The latest verified squared lower bounds on the full ideals, in seed
order, are 1,149,899 and 1,136,849 at rank 512, and 1,092,159 and
1,089,805 at rank 1,024.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/whole-ideal-current.json}{Higher exclusions and verification records.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/relative-profile/README.md}{Compact replay of the degree-64 bounds.}

The original coefficient metric also rules out a simple way of
entering the approximation leaderboard. For conductor \(m\), padding
a coefficient vector to length \(m\) and applying Parseval's identity
bounds the average squared value at primitive roots by \((m/n)q(z)\).
If a root-of-unity multiple of \(z\) lies in a proper subfield of
degree at most \(n/2\), its field norm is divisible by \(P\), so
\(q(z)\ge(n/m)P^{4/n}\). This exceeds the approximation threshold
\(n^2P^{2/n}\) on all eleven official rank-512 seed-zero inputs.
A search in the full field must allow combinations across subfield
coordinates.
\href{https://www.latticechallenge.org/ideallattice-challenge/index.php}{Official challenge archive.}

The organizer's Approx-SVP length threshold has a constructive
quantum guarantee. A rank-one module over the dyadic ring is
semistable, so every normalized determinant in Theorem~B(b) of
\emph{Galactic quasi-polynomial quantum algorithms
for integral and module lattices} is \(P^{1/n}\).
The theorem returns independent original words of length at most
\((\sqrt n+7)^2P^{1/n}/(2\pi)\) in zero-error expected
quasipolynomial time. This is below \(nP^{1/n}\) for every dyadic
\(n\ge32\). On the two official inputs its squared bounds are
20,457,306,730 and 61,395,918,740. A classical alternative uses
one exact shortest-vector call on a coordinate section of rank 312
or 604, respectively. The selected coordinates include the constant
one, so the section also has covolume \(P\); the same certified
spherical-code inequality in that dimension places a nonzero
section word below the threshold. A randomized classical
search samples a finite quotient of the full ideal and forms signed
differences in successive equal-hash buckets. Choosing one pairing
across all buckets at each stage controls total squared length.
At rank 512 the expected source draws for one Approx-SVP word are
below \(2^{100}\) and \(2^{104}\) in seed order. At rank 1,024
they are below \(2^{605}\) and \(2^{612}\).
These are finite resource bounds. Samples of 1,024 inputs on each
ideal produced no qualifying word. The full-ideal minima remain open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/board-search/README.md}{Pairing proof, resource prices and physical controls.}
\href{https://github.com/anthropics/formal-math/blob/487d55985d80f85f6b749248c513ec43eae38336/lattices/papers/01-quasi-polynomial-quantum-algorithms.pdf}{Quantum theorem, Definition~11.7 and Theorem~B(b).}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Classical bounds, section certificates and measurements.}

The two larger inputs also admit complete first-shell checks in specified
full-dimensional sublattices. Our tower search returned a word
$w=g(X^s)$ with 128 child coordinates, where $s=4$ or $8$. In the
coefficient metric $wR$ is the orthogonal sum of $s$ copies of the
child principal ideal. For its rotation Gram matrix $G$,
$\lfloor G/T\rfloor-128I\preceq G/T$ for every positive integer $T$
by diagonal dominance. Enumeration in this lower form, followed by exact
repricing in $G$, gave precisely the 256 signed rotations through
$q(g)$ in both children. The parent shells therefore have 1,024 and
2,048 words, respectively. Independent signed integer enumeration
confirmed them in 6.99 and 32.89 seconds, including input verification.
In each full ideal we also obtained a second word $v$ with
$\gcd(|N(w)|/P,|N(v)|/P)=1$, which proves $wR+vR=I$.
Replacing $v$ by $v-aw$ for a computed $a\in R$ shortened its squared
length by factors of 57 and 64,826. Every nonzero multiple of either
resulting generator exceeds the approximation threshold by the norm
bound. A qualifying word in this presentation requires both terms.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Generators, independent shell checks and timings.}

There is an exact way to test an entire coset at the approximation
threshold $B$. Put $D=N(g)$ and let $a=D/g$ in the child ring.
On both inputs we verified $(Y-\beta)a\equiv0\pmod D$ for an integer
$\beta$, with $Y=X^s$. Hence a multiplier of $v$ reduces modulo $wR$
to $b=\sum_{j<s}k_jX^j$ with ordinary integer coefficients.
The quotient $I/wR$ has order $D^s/P>D^{s-1}$ and exponent dividing
$D$, so $s$ additive generators are necessary. For $q(z)\le B$,
Cauchy--Schwarz bounds every coefficient of $z/w$ by
$\sqrt{Bq(a)}/D<1/2$. Centering the coefficients of $avb$ modulo $D$
and multiplying by $w/D$ thus gives the only possible word in its
coset through $B$. On 32 chosen coordinates, rational lower bounds
for the resulting simultaneous approximation problem exclude every
nonzero address with all $|k_j|\le2^{90}$ at rank 512 and all
$|k_j|\le2^{175}$ at rank 1,024. The zero coset is excluded by
the principal minimum above. The price of checking a single coset
therefore leaves a substantial search over cosets.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/mixed_address.py}{Exact coset and coefficient-bound verifier.}

A tail $t$ of two signed monomials in distinct packets, completed by
a head $a$ with $a+t\in I$, gives the saturated plane section
$H+R_{128}(a+t)$ over the degree-128 child. A unit tail coefficient
recovers the integral multiplier, leaving a word in the contracted ideal $H$.
Gaussian reduction with decreasing tail weights gave original squared
lengths below $1.53\cdot10^{18}$ and $3.29\cdot10^{40}$ at ranks 512
and 1,024. Every nonzero pure child word satisfies $q(u)^{64}\ge P$.
One diagonal pair contributes $2^{64}$ to the covolume. With three or
five child dimensions the section covolume is $2^{64}P$, and
Blichfeldt's bound reaches both approximation thresholds.
For two Gaussian rows $x,y$, a coefficient of $N(x)y/x$ has gcd $P$
with $N(x)$. Hence $y$ generates $I/xR$, of order $N(x)/P$.
Centering recovers the only possible word through the board at a
specified label in these 9,033- and 69,656-bit quotients.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Signed words and section bounds.}

For rank-512 periods \(x\) of squared lengths 489,983,142,723 and
575,923,014,045, every ball at the packing bound contains at most one
word from a specified interval of \(2^{257}+1\) labels in \(I/xR\).
At the organizer squared radius \(B\), one label gives exactly four
words at a specified integral target on seed zero. On seed one the
maximum over all targets for one label is three, by the two shells of
\(xR\). Replacing \(x\) by \((16-X)x\) and \((8-X)x\), respectively,
costs 2,048 and 1,536 quotient bits and restores uniqueness over
\(2^{65}+1\) labels in specified strides. At the origin, supplied
rounded labels recovered eight and five archived words through \(4B\)
in 15.18 and 10.99 CPU seconds including setup and two empty controls
per seed. Separate split-prime checks give two 5,121-bit quotients.
On each, with probability greater than \(1-2^{-128}\) over a uniform
unit stride, every interval of half-width \(2^{1069}\) contains at most
one word per ball at \(B\). Certifying a chosen stride at that width
and locating a new board word remain open.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/scalar512/README.md}{Cyclic presentations, interval proofs and recovery timings.}

The earlier mixed-packet words also give exact solutions in larger sections.
Let $E$ be the degree-128 child field, and write the final word $p$
as a vector of $s$ packets $p_l\in\mathcal O_E$. Consider the
\emph{entire} section $I\cap(Ep+E X^j)$, of ordinary rank 256.
Set $S=\sum_l p_l\bar p_l$, $T_j=S-p_j\bar p_j$, and let $C_j$ be the
greatest common divisor of the absolute norms of the nonzero packets
outside $j$. For $z=aX^j+bp$ in this section and $l\ne j$, the word
$p_lz-z_lp=a p_lX^j$ belongs to $I$. Thus $a p_l$ belongs to the
child evaluation ideal, of index $P$. If $a\ne0$, B\'ezout gives
$|N_E(a)|C_j\ge P$, even when $a$ is fractional. At each embedding,
projection orthogonal to $p$ gives $S\|z\|^2\ge |a|^2 T_j$.
Multiplication over the embeddings and AM--GM therefore give
\[
 q(z)^{128}\ge \frac{P^2N_E(T_j)}{C_j^2N_E(S)}.
\]
On both inputs the packet norms together have greatest common divisor
one. Consequently $bp$ integral implies $b\in\mathcal O_E$: every
$bN_E(p_l)$ is integral, and an integer combination of the norms is one.
We enumerated all such multipliers through $q(p)$ with the Gram
matrix of the 128 child rotations of $p$. The only nonzero answers
were the 256 signed rotations. The transverse bound above exceeds
$q(p)$ in all four planes at rank 512 and in seven of the eight at
rank 1,024. Each of those eleven sections therefore has this complete
first shell, shared by the sections on the same input.
For an independent comparison we supplied a basis of one nonorthogonal
section at each rank and the same candidate length. In each basis the
last Gram--Schmidt squared length exceeded the cap, so every admissible
vector had last coefficient zero. On the remaining 255 coordinates
fplll returned all 256 signed vectors on each input. Section setup,
the last-coordinate check, enumeration and readout took 20.30 and
34.32 seconds, respectively, with the candidate already supplied.
The field-norm proof lets a single multiplier enumeration certify
several sections on the same input.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/native-plane-fplll.json}{Matched counts and timing boundaries.}
The twelfth section remains open. Conditioning on integral rows gives
a squared lower bound of \(73{,}784{,}842{,}315{,}991{,}567{,}604{,}765\).
Applying the rank-256 radial packing bound to the section covolume gives
an upper bound of \(50{,}721{,}632{,}956{,}131{,}817{,}640{,}127{,}386\).
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/section-cost/README.md}{Section determinant and bounds.}

A second family uses the first four rotations of each of two anchors
$x,y$ over $E=\mathbb Q(X^4)$. Intersecting each pair’s field span with the ideal gives a section of
ordinary rank $2m$, where $m=n/4$. All 28 sections on each input have
known successive minima. On the twelve same-anchor pairs they all have
the anchor's squared length. On the sixteen mixed pairs the first $m$
squared minima equal $q(x)$ and the next $m$ equal $q(y)$.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/pair-sections/README.md}{Projection tests and signed shell counts.}

Three original words \(x,y,z\) give further saturated sections on each
of the two rank-512 inputs. Over \(\mathbb Q(X^4)\), all four spans
of \(x,X^jy\) (\(0\le j<4\)) give rank-256 sections, each with 256
signed firsts. Over \(\mathbb Q(X^8)\), all 64 spans of
\(x,X^jy,X^kz\) (\(0\le j,k<8\)) give rank-192 sections, each
with 128 signed firsts. All these minima are 570,672,586,605 on seed
zero and 575,923,014,045 on seed one. In each case the shortest
generator and its signed subfield rotations give the whole shell.
Fourier blocks of size two or three bound the squared coefficient
length. Exact prices of the surviving short sums and a check of the
possible half-integral coefficient class finish the intersection of
the field span with the organizer ideal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/phase-sections/README.md}{Original words, saturation checks and signed shells.}

A progressive sieve on a rank-107 prefix at rank 512, and weighted
reduction in an overlapping packet section at rank 1,024, returned
original words of squared lengths
\[
  2{,}251{,}919{,}840{,}742
  \qquad\text{and}\qquad
  30{,}451{,}683{,}901{,}498{,}891{,}801{,}671.
\]
For each word $x$, the full-rank principal ideal $xR$ has exactly
its $2n$ signed rotations at the minimum. To check this, rotate a
largest coefficient of a multiplier to the last position and make it
positive. An exact triangular lower bound on the rotation Gram bounds
that coefficient and covers all remaining choices. On both seed-one
repeats the same test certified one signed orbit. Each $xR$ has
proper index in its organizer ideal.
At seed zero the same entire shell survives in eight larger rank-512
ideals and one larger rank-1,024 ideal, up to relative indices
3,502,084 and 40,961 over the respective principal ideals.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/ideal-enlargements/README.md}{Coset inequalities and replay.}
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/physical-orbits/checked.json}{Full-rank principal shells and original coordinates.}
Four further full-rank subideals preserve the first shells of their
respective generators. Their indices over the principal ideals are
51,202 and 59,393 at rank 512 and 659,458 and 4 at rank 1,024, in seed
order. Integral coefficient distances and the norm of a totally positive
form exclude the additional residues.
For the rank-512 seed-one word of squared length \(575{,}923{,}014{,}045\),
the first two shells of its principal ideal each have 1,024 signed words.
The seconds have squared length \(993{,}699{,}708{,}404\) and span an
index-256 subideal.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/high-rank-shells/README.md}{Exact shells and independent replay.}

At rank 512, seed zero, two words of squared lengths
241,891,857,396 and 250,153,616,007 both beat the Approx-SVP cutoff
274,772,303,847. On seed one the lengths are 227,078,884,453 and
254,565,809,333 at cutoff 274,583,112,094. In each pair the indices
\(|N(x)|/P\) and \(|N(y)|/P\) are coprime. The index of \(xR+yR\)
in the organizer ideal divides both, so the 1,024 rotations generate
the entire ideal over the integers. The seed-zero winner appeared by
78.26 native CPU seconds after 960 plus 988.75 CPU seconds of full-basis
preparation. The seed-one winner appeared by 52.67 native CPU seconds
after 960 plus 825.53 seconds of full-basis preparation and 48.57 CPU
seconds for its 224-row section. The 17 December Approx-SVP standings
contain the seed-one words reported here at ranks 256 and 512.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/qualifying-generators/README.md}{Signed generators, index checks and stage timings.}

For a dyadic word \(z=a+Xb\), put \(Y=X^2\).
The two forms \(q_\pm(z)=q(z)\pm\frac23\langle a,(1-Y)b\rangle\)
average to \(q(z)\), and multiplication by \(X\) interchanges them.
Thus at a fixed cap the two tests together cover every word in a
section, and either test retains an orientation of every full rotation orbit.
In an earlier matched 112-row test the negative form gave squared lengths
\(489{,}983{,}142{,}723\) at rank 512 and
\(3{,}128{,}618{,}261{,}026{,}091{,}563{,}594\) at rank 1,024 on seed zero.
At rank 1,024 the signed schedule improved the best ordinary squared
length by 5.62\% at the common 124.20 CPU-second cutoff.
On seed one an ordinary run won, at
\(3{,}202{,}581{,}355{,}953{,}633{,}221{,}191\).
On later prepared rank-1,024 sections the best verified original words
had squared lengths 33,715,925,071,433,049,071 and 33,272,215,304,152,020,619.
They remain above the Approx-SVP cutoffs. From the supplied sections,
preparation took 19.56 and 19.64 CPU seconds, sieving took 24.06 and
24.05 native CPU seconds, and the pair corrections took 32.18 and
33.32 GPU seconds. Against a 60-CPU-second stock sieve on each identical
prepared basis, the squared lengths fell by 20.10\% and 11.76\%.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#official-ranks-512-and-1024}{Original words and comparison budgets.}
On held-out rank-512 seeds four and five, correcting signed pairs from
a 65,536-entry sieve database on the first 32 of 104 basis rows improved
on the best uncorrected pair by 21.03\% and 15.23\% in squared length.
The corrected words also beat 90-CPU-second stock sieve runs on the same
rows by 25.85\% and 26.88\%. In total, 52 and 263 distinct corrected squared lengths
beat those controls. Database acquisition took 52.26 and 48.40
CPU seconds, followed by 24.22 and 25.21 GPU seconds for the corrections.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/attained-words-dec16/README.md}{Signed words, matched comparisons and stage timings.}

A rotation can shorten a word in the ordinary coefficient metric
at a non-dyadic conductor. For prime conductor \(p\), pad the coefficients
by a zero and write \(S\) for their sum. Omitting coefficient \(c\)
after a cyclic shift amounts to subtracting \(c\) from every entry,
since \(1+X+\cdots+X^{p-1}=0\). The resulting squared norm is
\(q(x)-2cS+pc^2\). At conductor \(2dp\) for a power of two \(d\),
the \(d\) interleaved blocks have the same formula in the primitive
\(p\)th root \(-X^d\). A shift by \(dt+r\) advances each block by
\(t\) or \(t+1\); each increment of \(r\) changes one block's cost.
This prices every rotation in linear time. We checked the best listed
Approx-SVP word on each of twelve distinct inputs at rank 512 or above.
Two improved. At rank 560 Christopher Smith's squared length fell
from 320,471,848,986 to 319,265,659,143, and at rank 520 from
146,161,573,556 to 145,804,949,236. Of two separately selected controls
at conductors of the form \(4p\), the rank-500 word improved and the
rank-452 word already minimized its orbit. These experiments used
the submitted words and verified the output against each official basis.
At rank 560 the median time fell from 3.725 ms for direct polynomial
rotations and 0.3863 ms for general polynomial correlation to 0.0511 ms
for the block formula over six in-process runs in balanced order. Both computations returned the same minimizing word.

Centering the padded coefficients gives an invariant form bounded
above by the original squared length. If a second form has cyclic
average at most the original form, every through-cap word has an
orientation passing both tests. Expanding every surviving rotation
and repricing in the original metric recovers the full shell.
At rank 58 the seed-zero ideals of conductors 59 and 118 have squared
minimum 4,335,848. These shells and the two at rank 60 (conductors
61 and 122) each consist of two signs. A signed
coordinate permutation identifies the two inputs within each rank.
The conductor-61 search found its vector from the organizer basis and
certified it in 23.65 CPU seconds. Starting from the same reduced basis
and cap, our two search forms and complete enumeration cost 20.42 CPU seconds.
The ordinary fixed-radius counter in \texttt{fplll} 5.5.0 and both
PARI/GP 2.17.4 \texttt{qfminim} modes each reached 120 CPU seconds
before completion. At squared cap 2,000,000 the second test cut visits from 22,177,556 to 179,000.
At rank 60, conductor 93, seed 22, a complete search from a stock-prepared
basis and supplied cap certified a squared minimum of 3,878,118 in
990.65 worker CPU seconds. Only a vector and its negative attained it.
At rank 54 on seed zero the conductors 81 and 162 have different squared minima,
3,750,700 and 3,765,423, each again attained by just two signs.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/benchmarks/non-dyadic/README.md}{Six organizer files, signed words and complete replay.}
On 16 fresh conductor-81 seeds, stock \texttt{fplll} proved 13 minima
and reached its 65-CPU-second limit on three. Seed eight's squared minimum
was 3,612,681 (rounded length 1,901, below the listed rank-54 SVP score
of 1,937 on 17 December). Including input generation, the stock sieve
found that witness in 1.19 CPU seconds and a separate run proved it minimal
in 50.87 CPU seconds. Including the seven preceding seeds, the respective
costs were 12.06 and 349.92 CPU seconds. A Hooiwagen run selected after
earlier trials recovered the same squared length in 3.56 CPU seconds,
including preparation, before reaching its visit limit.

Against the organizer standings captured at 20:47 UTC on 17 December 2026,
the registry held 60 unsubmitted entries obtained from organizer bases
using Hooiwagen alone. In SVP, six would replace dimension leaders and
three would fill vacancies. In Approx-SVP, 14 would replace leaders and
37 would fill vacancies. The selected SVP entries at ranks 52 and 54
attained independently certified minima. The rank-56 SVP and rank-52
Approx-SVP entries exceeded the certified minima on their inputs.
\href{https://github.com/sashakolpakov/hooiwagen/blob/14d352f08cb0f4390c14c51ddeebee3a3bac2c3b/code/experiments/coefficient-prime-panels/darmstadt/submissions/WHOLE-LIST.md}{Dated hall registry and signed entries.}

For a general conductor, the same orbit can be priced using polynomial
multiplication. Write $C(z)=z^n\Phi_m(1/z)=\sum_{j=0}^n c_jz^j$,
and let $u_t$ be the top coefficient of $X^t f\bmod\Phi_m$.
The first $m$ coefficients of $z^{n-1}f(1/z)/C(z)$ give one period of
$u_t$: the coefficient update under multiplication by $X$ gives this
recurrence and its initial conditions. In reverse order the coefficients
of the $t$th word are $b_{t,h}=\sum_{j=0}^h c_j u_{t+h-j}$,
$0\le h<n$. Indeed $b_{t,0}=u_t$ and
$b_{t+1,h}=b_{t,h+1}-c_{h+1}u_t$, with $b_{t,n}=0$.
Writing $Q_t=\sum_h b_{t,h}^2$, squaring this update gives
\[
 Q_{t+1}-Q_t=\Big(\sum_{h=1}^n c_h^2-1\Big)u_t^2
               -2u_t\sum_{h=1}^{n-1}c_h b_{t,h}.
\]
The last sum is the cyclic correlation of $u$ with the autocorrelations
of $c_0,\ldots,c_{n-1}$, minus $u_t$. A constant number of polynomial
products, one series inversion and a prefix sum therefore give all $m$
norms in $O(M(m))$ integer-ring operations, where $M(m)$ is the cost of
polynomial multiplication. One more product reconstructs the winning
word. At the independently selected conductors 575 and 795, direct
rotation and this algorithm both certified the original submitted word
as an orbit minimum. The new calculation took 0.188 and 0.224 ms.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/coefficient-prime-panels/darmstadt/README.md#postprocessing-public-high-dimensional-submissions}{Complete panel, credited inputs and C++ replay.}

The original norms and the orbit inequalities are checked in integer or rational arithmetic. The ideal theorem takes an ordinary power-basis ideal as input. The uniform quasipolynomial complexity of exact SVP for unrestricted fixed-rank modules over the same rings remains open.

\section{Shortest vectors for a uniform ring multiplier}\label{sec:uniform-graph}

Let \(R=\Z[\zeta]\), where \(\zeta\) has order \(2n\) and \(n\) is a
power of two. Give \(R^2\) the ordinary Euclidean coefficient norm.
For a nonzero integral ideal \(\mathfrak m\) and \(A\in R/\mathfrak m\), put
\[
 \Gamma_A(\mathfrak m)=\{(x,y)\in R^2:y\equiv Ax\pmod{\mathfrak m}\},
 \qquad M=(\N\mathfrak m)^{1/n}.
\]
Call a word mixed if both \(x\) and \(y\) are nonzero as elements of
\(R\). The probabilities below are over the public multiplier. Related
packing results use double-circulant codes \cite{gz} and cyclotomic
lattices constructed from codes \cite{moustrou}. Bi and Cheng give
lower bounds relative to a planted key for random NTRU lattices
\cite{bicheng}. Here we determine the entire shortest shell with high
probability on the specified uniform multiplier ensembles.
The probability calculation for a fixed word is already in
Gaborit and Zémor's Lemma~3. Lyubashevsky, Peikert and Regev group
a Gaussian sum for uniform ring equations by ideal divisors in
the proof of their Theorem~7.4 \cite{lprkit}. Pellet-Mary and Stehlé
use this principle for a lower bound on the Euclidean minimum with
a uniform multiplier at unramified prime modulus
\cite[Lemma~B.1]{pmsntru}. We use a reverse Minkowski estimate to
bound the ideal-divisor sum at a radius that reaches the
coordinate vectors.

\begin{proposition}\label{prop:uniform-mixed}
Fix \(C>0\) and \(0<\varepsilon<1\). Suppose \(M\le n^C\) and
\[
 T^2\le\min\{(2-\varepsilon)M^2,\,
                     (1-\varepsilon)nM/(\pi\mathrm e)\}.
\]
For uniform \(A\in R/\mathfrak m\), the probability of a mixed word
of length at most \(T\) is \(\exp(-\Omega_{C,\varepsilon}(n))\) or
smaller. This estimate also holds conditional on \(A\) being a unit.
\end{proposition}

\begin{proof}
For fixed \(x\), write \(D=xR+\mathfrak m\), \(E=\mathfrak m D^{-1}\),
\(d=\N D\), and \(v=\N E\), so \(dv=M^n\). Multiplication by \(x\)
sends the uniform residue to the uniform distribution on
\(D/\mathfrak m\), of size \(v\). A fixed \(y\in D\) thus gives a
graph word with probability \(1/v\); other \(y\) cannot occur.
For this divisor \(D\), bound the number of possible pairs by all
pairs in \(D\oplus D\) in the ball of radius \(T\).

The determinant-one coefficient lattice \(L=d^{-1/n}D\) and its
Euclidean dual are stable: every nonzero sublattice has determinant
at least one in its span. Here are the details. In either lattice take
a sublattice of maximal rank minimizing determinant to the reciprocal
rank power. The minimum exists by discreteness of exterior powers.
For sublattices \(S,V\) the volume inequality
\(\det(S+V)\det(S\cap V)\le\det(S)\det(V)\) follows by projecting
a basis extending one for the intersection (use primitive sublattices);
the zero lattice has determinant one. Consequently the sum of two
minimizers also minimizes, and maximal rank makes the minimizing
span unique. Rotation by \(\zeta\) preserves this rational span.
Its characteristic polynomial \(X^n+1\) is irreducible, so the span
is full. The minimum is one. The dual has the same rotation symmetry
and determinant.

Write \(t=10(\log n+2)\), with logarithm base two, and
\(\rho_s(L)=\sum_{z\in L}\exp(-\pi\|z\|^2/s^2)\).
The reverse Minkowski theorem gives
\(\rho_{1/t}(L),\rho_{1/t}(L^*)\le3/2\) \cite[Theorem 1.2]{rsd}.
Poisson summation gives \(\rho_s(L)=s^n\rho_{1/s}(L^*)\).
For \(u=T/d^{1/n}\), the number of pairs under consideration is
therefore bounded by either of
\[
 \tfrac94\exp(\pi t^2u^2),\qquad
 \tfrac94\exp(\pi u^2/s^2)s^{2n}\quad(s\ge t).
\]
A nonzero member of \(L\) has length at least one, so a contributing
divisor must have \(u\ge\sqrt2\). Since \(v^{1/n}=Mu/T\), this implies
\(v\ge(2/(2-\varepsilon))^{n/2}\).

We will sum these bounds after dividing by \(v\). For any odd prime
ideal \(P\) the image of \(\zeta\) in its residue field has order
\(2n\), whence \(\N P\ge2n+1\). There is one dyadic prime of norm
two, and \(\mathfrak m\) has \(O_C(n)\) distinct odd prime divisors
by its norm bound. Bounding each local divisor sum by a geometric
series yields
\[
 \sum_{E\mid\mathfrak m}(\N E)^{-1/2}\le\exp(O_C(\sqrt n)),
 \qquad \sum_{E\mid\mathfrak m}(\N E)^{-1}=O_C(1).
\]
The same product bound at exponent one gives
\(\Pr[A\text{ unit}]=\prod_{P\mid\mathfrak m}(1-1/\N P)=\Omega_C(1)\).

For \(u\le n^{1/4}\) the first Gaussian bound is \(\exp(o(n))\).
One factor \(v^{-1/2}\) saves \(\exp(-\Omega_\varepsilon(n))\); sum
the other using the divisor bound. For
\(n^{1/4}<u\le t\sqrt{n/\pi}\), the second bound with \(s=t\)
is \(\exp(O(n\log\log n))\), whereas \(v\ge(u/\sqrt2)^n\).
Again use half of \(v^{-1}\) to sum the divisors.
For \(u>t\sqrt{n/\pi}\) take \(s=u\sqrt{\pi/n}\). The bound
including the probability \(1/v\) becomes
\[
    \frac{9}{4d}\left(\frac{\pi\mathrm e T^2}{nM}\right)^n
      \le\frac{9}{4d}(1-\varepsilon)^n .
\]
Summing \(1/d\) now costs \(O_C(1)\). The expected mixed count bounds
the required probability, and conditioning on units changes it by
at most a bounded factor.
\end{proof}

\begin{theorem}\label{thm:uniform-rational-graph}
Fix \(0<\varepsilon<1\). For integers
\(2\le Q\le(1-\varepsilon)n/(\pi\mathrm e)\), sample \(A\) uniformly
in \(R/QR\), including nonunits. With probability
\(1-\exp(-\Omega_\varepsilon(n))\), the squared minimum is \(Q^2\)
and the shortest vectors are exactly the \(4n\) words
\((\pm Q\zeta^j,0),(0,\pm Q\zeta^j)\), \(0\le j<n\).
If \(Q\ge(2+\varepsilon)n/(\pi\mathrm e)\), every multiplier has a
word of squared norm strictly below \(Q^2\) for sufficiently large \(n\).
\end{theorem}

\begin{proof}
Take \(M=T=Q\) in Proposition~\ref{prop:uniform-mixed}. A pure word
in the second row lies in \(QR\). In the first row it lies in
\(QJ^{-1}\), where \(J=AR+QR\), by taking valuations in the condition
\(Ax\in QR\). For each ideal \(E\mid QR\), the event \(E\mid J\) has
probability \(1/\N E\). Thus
\[
 \Pr[\N J\ge2^{n/4}]
 \le \sum_{\substack{E\mid QR\\\N E\ge2^{n/4}}}\frac1{\N E}
 \le 2^{-n/8}\sum_{E\mid QR}(\N E)^{-1/2}
 =\exp(-\Omega(n)).
\]
To see why this controls the pure words, take \(z\in J^{-1}\) of
length at most one. Its denominator ideal
\(B=\{a\in R:az\in R\}\) has norm at most \(\N J\).
Separate the even and odd coefficients, writing \(z=u+\zeta v\)
over \(\Q(\zeta^2)\); the squared norms add. If one component
vanishes, remove the power of \(\zeta\) and descend. For an element
of the smaller field its denominator extends to the larger field,
as is seen on prime valuations. Its denominator norm is squared on
extension, so the bound \((\N B)^{1/n}<2^{1/4}\) persists at each degree.
At a first nontrivial split in degree \(d\), let \(H\) be the current
denominator norm. Its contraction to the half-degree subring has
index at most \(H\) by injection of the quotients. Multiplying either
component by this contracted ideal gives an integral ideal. Each
nonzero component thus has absolute field norm at least \(1/H\)
and squared coefficient length at least \(H^{-4/d}\), by the
arithmetic--geometric mean in its embeddings. Two nonzero components
would have squared lengths summing to more than one. Descent must
therefore end at a rational number with positive denominator less
than \(2^{1/4}\), hence an integer. The only nonzero possibilities
of length at most one are \(\pm1\) times the removed powers of
\(\zeta\), proving the pure-shell assertion.

For the upper bound, Blichfeldt's argument in dimension \(2n\)
gives squared minimum
\[
        \lambda_1(\Lambda)^2
         \le\frac{2}{\pi}((n+1)!)^{1/n}\det(\Lambda)^{1/n}.
\]
Indeed, scale the lattice to minimum length two. For the \(h\) points
\(z_i\) of any translate in the ball of radius \(\sqrt2\), pairwise
separation gives
\(h\sum_i\|z_i\|^2\ge\sum_{i<j}\|z_i-z_j\|^2\ge2h(h-1)\).
Consequently the sum of \((1-\|z\|^2/2)_+\) over the translate is
at most one. Average over a fundamental domain. The integral of the
weight is \((2\pi)^n/(n+1)!\); rescaling gives the inequality.
Our graph has determinant \(Q^n\), since the syndrome map is onto.
Stirling's formula now gives the strict upper bound in the theorem.
\end{proof}

\paragraph{Digit moduli.}
Let \(b\ge2\), \(h=1\) or \(h=2\) with \(b\) odd in the second
case, and \(q=(b^n+1)/h\). Evaluation at \(b\) gives the cyclic
quotient \(R/\mathfrak m=\Z/q\Z\). For \(h=1\) its kernel is
\((b-\zeta)R\). For \(h=2\) it is
\((b-\zeta)(1-\zeta)^{-1}R\): the generator is integral, evaluates
to \(q\), and has field norm \(q\). For a unit multiplier both pure
rows have lattice \(\mathfrak m\). To compute its first shell, note
\[
 \|(b-\zeta)z\|^2=(b-1)^2\|z\|^2+b\|(1-\zeta)z\|^2.
\]
For nonzero integral \(z\), the last squared norm is at least two
because the coefficient sum in \((1-\zeta)R\) is even. Thus the
minimum \(b^2+1\) occurs exactly for \(z=\pm\zeta^j\). In the extra
coset for \(h=2\) all coefficients of \(z\) are half integers, since
\((1-\zeta)^{-1}=\tfrac12\sum_{j<n}\zeta^j\). There the lower bound
is \(n(b-1)^2/4+b\), greater than \(b^2+1\) for \(n\ge16\).

For \(b\le(1-\varepsilon)n/(\pi\mathrm e)\), take
\(M=q^{1/n}\) and \(T^2=b^2+1\) in Proposition~\ref{prop:uniform-mixed}.
Its two strict margins hold for all large \(n\), using a smaller fixed
\(\varepsilon\), since \(M/b=1+O(1/n)\). More explicitly,
\((b^2+1)/M^2\le5/4+O(1/n)\) and
\((b^2+1)/M=(b+1/b)(1+O(1/n))\).
For uniform units, with probability \(1-\exp(-\Omega_\varepsilon(n))\)
the entire shell consists of the \(4n\) signed rotations of the carry
\(b-\zeta\) in the two rows. For \(b\ge(2+\varepsilon)n/(\pi\mathrm e)\),
Blichfeldt's bound with graph determinant \(q\) forces a word strictly
shorter than the carry for every multiplier, asymptotically.

These are distributional statements. Returning a coordinate or a carry
succeeds with the stated probability and supplies no certificate of
minimality for an individual multiplier. At \(n=16,Q=2\), exactly
65,152 of 65,536 ring multipliers had squared minimum four; 57,664
had only the 64 coordinate minimizers. At \(n=16,b=2,q=65537\), exactly
11,136 of 65,536 units had only the 64 carry minimizers.

\paragraph{Why the sign in the ring relation matters.}
Conrad, Eisert and Seifert discuss the corresponding length scale
for random cyclic lattices in their study of GKP codes \cite[Section~4.3]{ces}.
Even the Euclidean probability changes when \(X^n+1\) is
replaced by \(X^n-1\). Fix \(0<c<1/(\pi\mathrm e)\) and take primes
\(Q\) with \(Q/n\to c\). Write \(S=1+X+\cdots+X^{n-1}\).
If \(v\equiv A(1)u\bmod Q\), then \((uS,vS)\) belongs to the cyclic
graph and has squared length \(n(u^2+v^2)\). For each primitive
integer pair with \(uv\ne0\) and \(u^2+v^2<Q^2/n\), this gives a
word shorter than \(Q\) for one residue \(A(1)\). Distinct pairs up
to simultaneous sign give distinct residues because the absolute
determinant is less than \(Q^2/n<Q\) for large \(n\); congruence
therefore forces proportionality over the rationals. By counting
primitive pairs in the disk, the number of residues obtained is
\((3/\pi+o(1))Q^2/n\). Indeed Möbius inversion in the disk of radius
\(r=Q/\sqrt n\) gives \(\pi r^2/\zeta(2)+O(r\log r)\) primitive
pairs before dividing by two. Since \(A(1)\) is uniform, a proportion
at least \(3c/\pi-o(1)\) of these cyclic graphs have a word shorter
than \(Q\). This calculation concerns ordinary Euclidean minima.

\paragraph{Every graph at modulus two.}
A deterministic test takes \(O(n)\) bit operations for every
\(A\in R/2R\). Represent \(A\) by its \(n\) binary coefficients and
take the first applicable row.
\[
\begin{array}{lll}
\toprule
\text{condition}&\text{squared minimum}&(x,y)\\
\midrule
A=0&1&(1,0)\\
A\text{ has weight one}&2&(1,A)\\
\text{both halves of }A\text{ agree}&2&(1+\zeta^{n/2},0)\\
A\text{ has weight two}&3&(1,A)\\
\text{otherwise}&4&(2,0)\\
\bottomrule
\end{array}
\]
A word of squared norm below four has at most three nonzero entries,
each \(1\) or \(-1\), so its support determines its reduction modulo
two. If \(x\) is a monomial, multiplication rotates \(A\), and the
least total weight for this \(x\) is \(1+\mathrm{wt}(A)\).
An \(x\) of weight two cannot give a \(y\) of weight one, by parity
at \(\zeta=1\bmod2\). To yield \(y=0\), it requires \(A\) to be
fixed by a nontrivial cyclic shift. Since \(n\) is a power of two,
this implies fixation by the half-shift, namely equality of the two
halves. Conversely \(1+\zeta^{n/2}\) annihilates such an \(A\)
modulo two. Weight-three \(x\) would require \(y=0\); its odd weight
makes it a unit in \(\F_2[X]/((X+1)^n)\), forcing \(A=0\).
Finally \(x=0\) gives only even \(y\). This proves the rule and
the listed integral witnesses.

\paragraph{Use of AI.} OpenAI Codex assisted with the mathematical arguments, literature comparisons, exact computation programs and preparation of the text.

\par\smallskip\noindent Related material appears in \href{https://github.com/sashakolpakov/hooiwagen/blob/main/manuscripts/reference/main.pdf#nameddest=ref:decoding-theory}{Integral metrics, tensor tags, and exact lattice readout}.
\end{document}